\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,xcolor}
\usepackage[a4paper,textwidth=156mm,top=26mm,bottom=26mm,headheight=15pt,headsep=7mm]{geometry}
\definecolor{ink}{RGB}{13,68,85}
\usepackage[unicode,bookmarksnumbered,colorlinks,allcolors=ink,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdfauthor={Wenxuan Chen},pdflang={en},
 pdftitle={Symmetry localization obstructions for abelian anyons},
 pdfsubject={Coherent actions on pointed modular categories}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\newcommand{\R}{\mathbb R}
\newcommand{\F}{\mathbb F}
\newcommand{\T}{\mathbb T}
\newcommand{\cC}{\mathcal C}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\ii}{\mathrm i}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Sym}{Sym}

\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Arf}{Arf}

\DeclareMathOperator{\Bil}{Bil}
\DeclareMathOperator{\Alt}{Alt}
\DeclareMathOperator{\Quad}{Quad}
\DeclareMathOperator{\Vect}{Vec}
\DeclareMathOperator{\BrPic}{BrPic}

\DeclareMathOperator{\SB}{SymBil}
\makeatletter
\renewcommand{\@settitle}{\begin{center}\LARGE\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip7pt\begin{center}\large
 \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip7pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Symmetry localization for abelian anyons]{Symmetry localization obstructions\\for abelian anyons}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{21 December 2026}
\begin{document}
\begin{abstract}
\normalsize
We construct three commuting involutions on the anyon labels of
six toric codes. Every proper subgroup acts coherently by braided
tensor autoequivalences, yet the full group has a nonzero symmetry
localization obstruction in $H^3$. For finite unitary symmetries of
pointed modular categories we determine all pairs of label count
and group order admitting a nonzero obstruction. Allowing actions
with kernel, these are the coordinatewise multiples of $(512,32)$,
$(1024,16)$ or $(4096,8)$. For abelian symmetry groups only the last
two pairs occur as minima. We give faithful examples at all three
pairs. An exact finite computation proves the lower bound of $512$
labels and classifies the four cases of equality. When the
$2$-primary part of the fusion group is elementary abelian, its
rank and normalized Gauss sum determine the least symmetry order
giving a nonzero obstruction. A finite abelian symmetry group admits an
obstructed action exactly when it contains three independent
involutions. Among nonabelian groups, minimal examples under
subgroup inclusion have unbounded order.
\end{abstract}
\maketitle
\vspace{-6pt}
\tableofcontents
\clearpage
% introduction.tex
\section{Introduction}\label{sec:intro}

A symmetry of the toric code~\cite{Kitaev} can exchange its electric
and magnetic charges. In a stack of toric codes an isometry can also mix charges
from different layers. A finite group of such permutations preserves
all fusion rules, spins and mutual braiding phases. To act on the
category one must also choose how two successive operations are
identified with their product. The two identifications of a triple
product must agree. We give a group of permutations for which these
choices can be made on every proper subgroup but cannot be made on
the whole group.

Write $C_n$ for a cyclic group of order $n$. A pointed modular category
is specified, up to braided equivalence, by its finite abelian group
$A$ of simple objects and a nondegenerate quadratic form
$\theta:A\to U(1)$ giving their spins. We use the unitary realization
and complex linear symmetries throughout. All symmetry groups
in this paper are finite. A homomorphism
$\rho:G\to O(A,\theta)$ has a symmetry localization obstruction
\[
 O_3(\rho)\in H^3(G,A^\vee),\qquad A^\vee=\Hom(A,U(1)).
\]
The coefficient module is the full character group with its induced
action. The mutual braiding identifies it with $A$.
Vanishing is equivalent to the existence of a coherent lift of
$\rho$ to braided tensor autoequivalences. We recall the obstruction
in Section~\ref{sec:coherence}.

\begin{mainthm}\label{thm:toric}
For six copies of the toric code there is a faithful action of
$C_2^3$ on the labels with $O_3(\rho)\ne0$. Its restriction to every
proper subgroup has zero obstruction. For at most five copies every
finite group action on the labels preserving fusion and spin has
zero obstruction.

More generally, a pointed modular category with $N$ labels admitting
an obstructed $C_2^3$ action exists if and only if $4096\mid N$.
At $N=4096$ there are examples with fusion groups of exponent two
and of exponent four.
\end{mainthm}

The toric code action is given by three linear substitutions in
four coordinates over $\F_8$. A single evaluation of a cubic polynomial proves
nonvanishing. The lower bound on the number of layers uses a
different construction.
We lift the stabilizer of a singular label in the ten dimensional
hyperbolic space by using the integral isometries of the $E_8$ lattice.
The ambiguity of sign in lifting an isometry supplies one of the
comparison phases in the action.

\subsection{The minimum order of a symmetry group}
Write $A_2$ for the Sylow $2$-subgroup of $A$. For a metric group
$(A,\theta)$ define
\[
 \nu(A,\theta)=\min\{\,|G|:\ G\text{ finite},\
       \rho:G\longrightarrow O(A,\theta),\ O_3(\rho)\ne0\,\},
\]
with value $\infty$ if the set is empty. Equivalently, one can minimize
over subgroups of the isometry group, since a coherent lift of the
image pulls back along every homomorphism. When $A_2\simeq\F_2^m$, put
\begin{equation}\label{eq:gauss}
 \xi_2=2^{-m/2}\sum_{a\in A_2}\theta(a).
\end{equation}
Both the rank and the normalized Gauss sum here refer to $A_2$ alone.

\begin{mainthm}\label{thm:table}
Suppose that $A_2$ is elementary abelian. Then $\nu(A,\theta)$ is
given by the following table.
\[
\begin{array}{clc}
\toprule
 m&\text{condition}&\nu(A,\theta)\\
\midrule
 0\le m\le9&\text{all}&\infty\\
 10&\xi_2=-1&16\\
 10&\xi_2\ne-1&\infty\\
 11&\Re(\xi_2)<0&16\\
 11&\Re(\xi_2)>0&\infty\\
 12&\xi_2=\pm1&8\\
 12&\xi_2=\pm\ii&16\\
 m\ge13&\text{all}&8\\
\bottomrule
\end{array}
\]
\end{mainthm}

In every row with value $8$ the minimum is attained by $C_2^3$,
the only possible group of this order by Theorem~\ref{thm:symmetry}.
In every row with value $16$ it is attained by $C_2^2\times C_4$.
The table also decides whether the class of the full
isometry group vanishes. For a stack of $n$ toric codes,
$m=2n$ and $\xi_2=1$. In the class of Theorem~\ref{thm:table} the
minimum number of labels for a nonzero obstruction is $2^{10}=1024$.
The least order of a symmetry group and the least number of labels
are attained at different examples.

\subsection{The smallest abelian examples}
Consider instead $A=(\Z/4)^4\oplus\Z/2$. For $r\in\{1,3,5,7\}$
let $M_r$ be the metric group on $A$ with additive spin
\begin{equation}\label{eq:Mt}
 q_r(x,e)=\frac{x_1^2+x_2^2+x_3^2+r x_4^2+2e^2}{8}\pmod1 .
\end{equation}

\begin{mainthm}\label{thm:512}
There are subgroups of the isometry groups of $M_1$ and $M_3$
of orders $32$ and $64$, respectively, each generated by two
elements, whose actions have nonzero obstruction.
\end{mainthm}

We give explicit generators and a common proof using the square
of the inversion functor. A character arising from this square
must take two incompatible values on a single label.
The remaining question of minimality admits a finite calculation.

\begin{mainthm}[With exact computation]\label{thm:minimum}
For a positive integer $N$, there is a pointed modular category with
$N$ labels and a finite unitary symmetry with nonzero obstruction
if and only if $512\mid N$. At $N=512$ precisely the
four metric groups $M_r$ admit such a
symmetry, up to isometry. Their minimum symmetry orders are
\[
       \nu(M_1)=\nu(M_7)=32,\qquad \nu(M_3)=\nu(M_5)=64 .
\]
More generally, for $|A_2|\le512$ the minimum $\nu(A,\theta)$
has the indicated value if the $2$-primary metric group is one
of the $M_r$, and is infinite otherwise. For every $|A_2|\le512$,
all actions by groups with abelian Sylow $2$-subgroups have zero
obstruction.
\end{mainthm}

Section~\ref{sec:finite} gives the proof and the certificate
verification procedure. For each tested action the certificate
is either an explicit collection of comparison phases or a linear
combination of their consistency equations with zero left side and
nonzero right side. Theorems~\ref{thm:toric}--\ref{thm:512} have
proofs independent of this computation.

\subsection{Which symmetry groups occur?}
We can instead fix the group $G$ and let the labels vary. A single
test on an integral resolution of $G$ answers this question. It
also shows that $2O_3(\rho)=0$ for every action considered here.

\begin{mainthm}\label{thm:symmetry}
For a finite group $G$, the existence of an isometric action with
nonzero obstruction on some finite metric group depends only on
a Sylow $2$-subgroup $P$ of $G$. It is equivalent to the
nonvanishing of the map \eqref{eq:universal} below, whose target
has order at most two. Whenever such an example exists there is
a faithful one on the labels of an ordinary abelian quantum double,
preserving a Lagrangian subgroup.

If $P$ is abelian, such an example exists exactly when $P$ contains
$C_2^3$. For arbitrary $P$ the same containment is sufficient.
Dihedral and generalized quaternion $P$ give vanishing for all
label actions. In particular, the least possible symmetry order
over all pointed modular categories is eight, attained only by
$C_2^3$.

For every power of two $n\ge4$, the group $C_4\rtimes_{-1}C_n$
admits a nonzero example and no proper subgroup does. Thus no
finite list of subgroups characterizes existence in general.
\end{mainthm}

To apply the test one computes integral cocycles in degree one
and then takes two connecting maps over $\F_2$. For a group generated by two commuting elements, the integral
cohomology group need not vanish. We show that all its classes
come from bilinear forms, which the first connecting map kills.
The unbounded family in Section~\ref{sec:infinite} uses a
single polar pairing to detect the obstruction.

\subsection{Prescribing both orders}
For a positive integer $N$, let $\nu_{\min}(N)$ be the minimum
of $\nu(A,\theta)$ over all metric groups of order $N$. The
following table puts the three constructions on the same scale.

\begin{corollary}\label{cor:orders}
The least symmetry order at a given number of labels is
\[
\begin{array}{c|cccc}
 v_2(N) & 0,\ldots,8 & 9 & 10,11 & \ge12\\
 \midrule
 \nu_{\min}(N)&\infty&32&16&8 .
\end{array}
\]
Equivalently, an action with nonzero obstruction for some group
of order $M$ on some metric group of order $N$ exists exactly
when at least one of
\begin{equation}\label{eq:pairs}
               (512,32),\qquad(1024,16),\qquad(4096,8)
\end{equation}
divides $(N,M)$ coordinate by coordinate. If the symmetry group is
required to be abelian, the same criterion holds with only the
last two pairs. In both statements actions may have a kernel.
Each finite minimum is attained faithfully.
\end{corollary}

\begin{proof}
Theorem~\ref{thm:minimum} determines the first two columns.
Every nonzero obstruction restricts nontrivially to a Sylow
$2$-subgroup by Proposition~\ref{prop:universal} and odd index.
By Theorem~\ref{thm:symmetry} this subgroup has order at least
eight, and equality requires $C_2^3$. By Theorem~\ref{thm:toric}
that case requires $4096\mid N$. The examples with $1024$ and
$4096$ labels in Theorems~\ref{thm:table} and~\ref{thm:toric}
therefore attain the remaining bounds at those orders.

One may multiply the label count by any $k\ge1$ by taking the
orthogonal sum with $\Z/k$ carrying additive spin $x^2/(2k)$ for
even $k$ and $x^2/k$ for odd $k$. The polar pairing is perfect.
Let the group act trivially on this summand and use
Lemma~\ref{lem:sum}. To multiply the group order as well, take a
direct product with a cyclic group acting trivially. Restriction
to the original factor recovers the nonzero class. For abelian
groups Theorem~\ref{thm:minimum} rules out $v_2(N)=9$ as well.
Both remaining constructions and their cyclic enlargements have
abelian symmetry groups.
\end{proof}

\subsection{Relation to previous work}
Etingof, Nikshych and Ostrik developed the obstruction theory for
extensions of fusion categories \cite[Theorems~1.1 and~1.3]{ENO}.
Cui, Galindo, Plavnik and Wang gave a cocycle formula for pointed
categories and proved vanishing for odd $|A|$
\cite[Proposition~6 and Corollary~2]{CGPW}.
Barkeshli, Bonderson, Cheng and Wang described the same degree
three class in the theory of symmetry fractionalization
\cite[\S III.C and Appendix D]{BBCW}. Orii proved vanishing for a
single involution, including the unitary case, and noted that no
example with nonzero obstruction was then known for an abelian
system with a finite unitary symmetry
\cite[\S\S 1 and 4.2]{Orii}. Theorem~\ref{thm:toric} supplies such
an example even when the symmetry group is elementary abelian.

There is a useful distinction concerning the phases of composition.
In \cite[\S 5.3, equations (5.32)--(5.33)]{BCH}, Benini,
C\'ordova and Hsin obtain vanishing under a multiplicativity
assumption stated explicitly in their footnote~24. The monoidal
naturality equation below allows an additional factor coming from
the tensor structures of the functors. Our examples show why one
cannot impose multiplicativity for arbitrary label actions.
We address the obstruction to a categorical action. A further
obstruction in degree four enters the construction of a crossed
braided extension after this first obstruction has vanished.

\subsection{Proof of the bounds}
The cubic in Section~\ref{sec:involutions} reappears in the proof of
minimality. For binary labels a homology class detecting the obstruction
for three commuting involutions gives a symmetric tensor of degree
seven.
It pairs nontrivially with the product of the seven nonzero linear
forms in three variables over $\F_2$. This forces three successive
pieces of the label space to have dimensions at least $3,6,3$.
At equality all common fixed vectors are singular.
Section~\ref{sec:ten} gives the smaller example on ten binary
coordinates by replacing one involution by an element of order four.
Sections~\ref{sec:lattice} and~\ref{sec:groups} supply the
vanishing arguments needed for sharpness. To treat arbitrary labels
in Section~\ref{sec:edges} we use the same form of degree seven
on an integral lattice reduced modulo two. Two pairings indexed by
disjoint pairs of characters each force a factor of $2^6$ in the
order of the label group. We assemble the cases
using \eqref{eq:gauss} in Section~\ref{sec:classification} and
treat Theorem~\ref{thm:512} in Section~\ref{sec:inversion}.

% coherence.tex
\section{The obstruction and the quadratic form}\label{sec:coherence}

\subsection{Coherent lifts}
We identify $U(1)$ with $\T=\R/\Z$ by $s\mapsto\exp(2\pi\ii s)$
when writing phases additively. A metric group is a finite abelian
group $A$ with a quadratic function $q_A:A\to\T$ such that
$q_A(nx)=n^2q_A(x)$ and
\[
 B_A(x,y)=q_A(x+y)-q_A(x)-q_A(y)
\]
is a perfect biadditive pairing. Thus $\theta(x)=\exp(2\pi\ii q_A(x))$.
By the classification of pointed braided fusion categories
\cite[Proposition~2.41 and \S 2.11.5]{DGNO}, this datum determines
a pointed modular category $\cC(A,\theta)$. Every isometry lifts
to a braided tensor autoequivalence, unique up to monoidal natural
isomorphism. One can work with unitary phases throughout. In a
skeletal model the coherence equations are multiplicative equations
in scalars, so replacing each nonzero scalar by its phase preserves
the equations when the prescribed data are unitary.

To fix conventions, take one simple object for each $x\in A$ and
write its tensor product with $y$ as $x+y$. Write $R(x,y)$ for the
additive braiding phase and $\omega(x,y,z)$ for the associator from
$(x+y)+z$ to $x+(y+z)$. Thus $R(x,x)=q_A(x)$. Given $\rho$ as in
the introduction, write $gx=\rho(g)x$.
Choose functors $F_g$ with tensor isomorphisms
$F_g(x)\otimes F_g(y)\to F_g(x+y)$ of phases $t_g(x,y)$.
The unit and all maps involving the identity element of $G$ are
normalized. For example, the braided functor square reads
$R(x,y)+t_g(x,y)=R(gx,gy)+t_g(y,x)$. With this convention the
two functor equations on input labels are
\begin{align}
 t_g(x,y)-t_g(y,x)&=R(gx,gy)-R(x,y),\label{eq:braid}\\
 d_A t_g(x,y,z)&=\omega(x,y,z)-\omega(gx,gy,gz),\label{eq:assoc}
\end{align}
where $d_A t(x,y,z)=t(y,z)-t(x+y,z)+t(x,y+z)-t(x,y)$.
For a function $f$ of one label put
$\partial f(x,y)=f(x+y)-f(x)-f(y)$.
A comparison $F_gF_h\to F_{gh}$ has phase $p_{g,h}(x)$ satisfying
\begin{equation}\label{eq:mono}
 \partial p_{g,h}(x,y)=t_{gh}(x,y)-t_g(hx,hy)-t_h(x,y).
\end{equation}
When the right side is nonzero, the phase of composition is not a
character. The ratio of two choices is always a character.

The two ways to compose three functors agree precisely when
\begin{equation}\label{eq:assocG}
 p_{g,h}(kx)+p_{gh,k}(x)=p_{h,k}(x)+p_{g,hk}(x).
\end{equation}
To express the difference as a group cocycle, use the output label
$u$ and set $p^{\rm out}_{g,h}(u)=p_{g,h}((gh)^{-1}u)$.
With the action $(gf)(u)=f(g^{-1}u)$ the difference, right side
minus left side, is $(d_G p^{\rm out})_{g,h,k}(ghkx)$.
It is a character of the label by \eqref{eq:mono}. Its cohomology
class is $O_3(\rho)$, with the sign convention just specified
\cite[Proposition~6]{CGPW}. Changing the comparisons adds a
coboundary. Changing the functors by monoidal natural isomorphisms
transports the comparisons and leaves the difference unchanged.
Consequently $O_3(\rho)=0$ precisely when one can satisfy
\eqref{eq:assocG} for all $g,h,k$. This also proves naturality
under group homomorphisms.

\begin{lemma}\label{lem:sum}
Suppose that the action preserves both summands of an orthogonal
decomposition $A=A'\perp A''$. Then under
$A^\vee=(A')^\vee\oplus(A'')^\vee$ the class $O_3$ is the ordered
pair of the two classes. In particular, adjoining a summand with
trivial action preserves vanishing and nonvanishing.
\end{lemma}
\begin{proof}
Use the product model for the category. Adding the two sets of phases
in \eqref{eq:braid}--\eqref{eq:mono} gives choices for the product.
The two differences in \eqref{eq:assocG} then add in distinct
character summands.
\end{proof}

Subgroups of coprime orders pair trivially, so the primary
decomposition is orthogonal and is preserved by every automorphism.
On the part of odd order one may take trivial associator and braiding
$B_A(x,y)/2$, where division by two takes place in the group of
phases of odd order. Its diagonal is $q_A$, and the braiding itself
is invariant. All the $t_g$ and $p_{g,h}$ may thus be taken to be zero
on this part, as in \cite[Corollary~2]{CGPW}. It follows that
\begin{equation}\label{eq:primary}
 \nu(A,\theta)=\nu(A_2,\theta|_{A_2}).
\end{equation}

\subsection{Three connecting maps}\label{subsec:connecting}
For now let $A$ be a vector space over $F=\F_2$ and let
$\theta(x)=(-1)^{q(x)}$ for a quadratic form $q:A\to F$.
We allow a radical in this calculation. Identify $A^\vee$ with
$\Hom_F(A,F)$ via the signs. Let $\Bil$, $\Alt$ and $\SB$
denote the spaces of bilinear, alternating and symmetric bilinear
forms on $A$ with values in $F$. Write $\Quad_2$ for the space of
$F$-valued quadratic forms and $\Quad_4$ for functions
$r:A\to\Z/4$ satisfying $r(nx)=n^2r(x)$ and
$\partial r=2S$ with $S\in\SB$. Here $2:F\hookrightarrow\Z/4$
denotes the inclusion $1\mapsto2$. The following are exact sequences
of abelian groups with $G$-action by inverse pullback:
\begin{equation}\label{eq:three}
\begin{aligned}
 0&\longrightarrow\Alt\longrightarrow\Bil
     \xrightarrow{\ b\mapsto b(x,x)\ }\Quad_2\longrightarrow0,\\
 0&\longrightarrow\SB\longrightarrow\Bil
     \xrightarrow{\ t\mapsto t+t^{\mathsf t}\ }\Alt\longrightarrow0,\\
 0&\longrightarrow A^\vee\xrightarrow{\ \lambda\mapsto 2\lambda\ }
      \Quad_4\xrightarrow{\ r\mapsto\partial r/2\ }\SB\longrightarrow0 .
\end{aligned}
\end{equation}
For the first two surjections use upper triangular matrices, with
zero diagonal in the second case. For the third, lift the entries
of $S$ and $x$ to $0,1$ and use
$r(x)=\tilde x^{\mathsf t}\tilde S\tilde x\bmod4$.
We write $\kappa_A(q)$ for the result of applying the three
connecting maps in succession to an invariant $q$.

\begin{proposition}\label{prop:connecting}
In the nondegenerate case $\kappa_A(q)=O_3(\rho)$. For all $A$ the
class $\kappa_A(q)$ is additive in $q$ and natural under pullback
along equivariant linear maps. It commutes with restriction and
with transfer from a subgroup, where the transfer of $q$ is the
sum of its translates over the cosets.
\end{proposition}
\begin{proof}
Choose $b$ with diagonal $q$. Use the model with trivial associator
and braiding $(-1)^{b(x,y)}$. In the group cochain complex, choose
$T$ of degree one with values in $\Bil$ and $r$ of degree two
with values in $\Quad_4$ so that
\begin{equation}\label{eq:stairs}
 T+T^{\mathsf t}=d_G b,\qquad \partial r=2d_G T .
\end{equation}
In output labels the tensorator $(-1)^{T_g}$ satisfies
\eqref{eq:braid} by the first identity and \eqref{eq:assoc} by
bilinearity. The comparisons $\ii^{r_{g,h}}$ satisfy
\eqref{eq:mono} by the second identity, since a sign is its own
inverse. Their defect is $\ii^{d_G r}$.
Reading $2A^\vee$ in the last sequence of \eqref{eq:three} as
$A^\vee$ gives exactly the three connecting maps.

Additivity and pullback follow from the exact sequences. For transfer
one may restrict a free integral resolution for the larger group to
the subgroup, then take the sum over cosets on the resulting cochains.
This commutes with both the coefficient maps and the coboundaries,
hence with the connecting maps.
\end{proof}

It is essential to use the fourth roots of unity in the last step of
\eqref{eq:stairs}. In particular, evaluating the polarization at
$(x,x)$ gives
\begin{equation}\label{eq:twicer}
        2r(x)=2S(x,x)\quad\text{if }\partial r=2S .
\end{equation}

\subsection{Quadratic spaces over the binary field}\label{subsec:binary}
A nonsingular binary quadratic space has even dimension $2n$.
The zero space has plus type. Suppose $n\ge1$.
Write $H$ for the hyperbolic plane $q(a,c)=ac$ and $D$ for the
plane $q(a,c)=a^2+ac+c^2$. In a symplectic basis each pair spans
one of these two planes. Two copies of $D$ have a totally singular
diagonal of half dimension, so $D\perp D\simeq H\perp H$.
Indeed, one can split off a hyperbolic plane at any nonzero singular
vector $e$ by taking a partner $f$ with $B(e,f)=1$ and replacing
$f$ by $f+q(f)e$. This also proves the assertion about the diagonal
by induction. Thus the possibilities are $H^n$ (plus type) and
$H^{n-1}\perp D$ (minus type). Their normalized sums
$2^{-n}\sum_x(-1)^{q(x)}$ are respectively $1$ and $-1$, by
multiplication of the two plane sums. We denote this sign by
$(-1)^{\Arf(q)}$.
Whenever nonzero singular vectors exist, they form a single orbit
by splitting off a hyperbolic plane and matching the complements.
Their number is
\begin{equation}\label{eq:singular-count}
            2^{2n-1}+(-1)^{\Arf(q)}2^{n-1}-1 .
\end{equation}
For every $n\ge2$ this number is odd.

% involutions.tex
\section{Three commuting involutions on six toric codes}\label{sec:involutions}

\subsection{The permutations}
Put $K=F[t]/(t^3+t+1)$ and $\tau=\Tr_{K/F}$. For $\eps=0,1$ take
\[
 A=K^4,\qquad a=(x,y,u,v),\qquad
 q_\eps(a)=\tau\big(xu+yv+\eps(y+v)\big).
\]
The trace pairing is perfect. The first form $q_0$ is hyperbolic,
with complementary spaces of coordinates $(x,y)$ and $(u,v)$.
Translation of $y,v$ by $1,1$ reverses the sign of its Gauss sum
because $\tau(1)=1$. Thus $q_1$ has minus type.

\begin{proposition}\label{prop:cube}
For each $\eps$ there is a faithful $C_2^3$ action on $(A,q_\eps)$
with nonzero $\kappa_A(q_\eps)$ whose restriction to every proper
subgroup vanishes. The common fixed space is the totally singular
space $\{(0,0,u,0):u\in K\}$.
\end{proposition}

\begin{proof}
For $c,d\in K$ write $e(c,d)=cd+\eps(c+d)^2$ and set
\begin{equation}\label{eq:gcd}
 g(c,d)a=(x,\ y+cx,\ u+cv+dy+e(c,d)x,\ v+dx).
\end{equation}
Composition adds the two parameters, since the cross term in $e$
is $cd'+c'd$. The change of $q_\eps$ is
$\eps\tau(((c+d)x)^2+(c+d)x)=0$.
Use the three generators $g_i=g(c_i,d_i)$ given by
\begin{equation}\label{eq:cd}
       (c_1,c_2,c_3)=(t,1,0),\qquad
       (d_1,d_2,d_3)=(t^2,0,1).
\end{equation}
The parameter pairs are independent over $F$. The last two
generators alone force $x=y=v=0$ at a fixed point.

\subsection*{The defect of composition}
Write $G=\langle g_1,g_2,g_3\rangle$, let $X_i:G\to F$ be the three
coordinate functions, and denote the parameters of $g$ by $c_g,d_g$.
Use the following bilinear forms in output labels:
\begin{align*}
 b(a,a')&=\tau\big(xu'+yv'+\eps(yy'+vv')\big),\\
 T_g(a,a')&=\tau\big(x((d_g+\eps c_g)y'+\eps d_g v')\big).
\end{align*}
Substitution gives $b(a,a)=q_\eps(a)$ and
$gb+b=T_g+T_g^{\mathsf t}$. In particular,
\[
 (d_G T)_{g,h}(a,a')=\tau\big((c_gd_h+
                         \eps(c_gc_h+d_gd_h))xx'\big).
\]
To refine this symmetric form as in \eqref{eq:stairs}, put
$L_{ij}=c_i d_j+\eps(c_i c_j+d_i d_j)$ and choose $r_{ij}:K\to\Z/4$
with $\partial r_{ij}(x,x')=2\tau(L_{ij}xx')$. These functions of $x$
are invariant under $G$. For the integer lifts $\widetilde X_i$
with values $0,1$, take
\[
       r_{g,h}(a)=\sum_{i,j}\widetilde X_i(g)
                         \widetilde X_j(h)\,r_{ij}(x).
\]
The coboundary of $\widetilde X_i$ at $(g,h)$ is
$2\widetilde X_i(g)\widetilde X_i(h)$. Hence \eqref{eq:twicer}
gives the class
\begin{equation}\label{eq:cubic}
 \sum_{i<j}
       \tau\big((c_i d_j+c_j d_i)x^2\big)
                   (X_i^2X_j+X_iX_j^2).
\end{equation}
Here each monomial denotes a cup product with trivial coefficients,
followed by the indicated invariant character of $A$. The terms
with $i=j$ cancel, as do the symmetric terms containing $\eps$.

\subsection*{A test for a coboundary}
We must test \eqref{eq:cubic} in the full, nontrivial coefficient
module. Tensor the periodic resolutions of the three cyclic groups
over $F$. For an $F[G]$-module $M$ the degree $j$ cochains identify
with $M$-valued homogeneous polynomials of degree $j$ in the $X_i$.
Their differential is multiplication by $\sum_i X_i(g_i-1)$,
since $1+g_i=g_i-1$ over $F$. For trivial coefficients, the basis
monomials agree with cup monomials. Indeed the degree one generator
on each $C_2$ has nonzero powers in every degree, as one sees by
evaluating its powers on the normalized bar chains of repeated
nonidentity elements. The tensor product gives the assertion by
K\"unneth. Applying a map from the trivial module to $M$ now gives
the indicated representatives with invariant coefficients.

Identify $A^\vee$ with $K^4$ via
$\tau(px+ry+su+hv)$. Put
\[
        C=tX_1+X_2,\qquad D=t^2X_1+X_3,\qquad
        E=\sum_i e(c_i,d_i)X_i .
\]
The differential in these coordinates is
\[
      (p,r,s,h)\longmapsto(Cr+Es+Dh,\ Ds,\ 0,\ Cs).
\]
A vector $(P,0,0,0)$ of degree three is a coboundary exactly when
$P\in(C,D)$ in $K[X_1,X_2,X_3]$. Indeed $Cs=0$ forces $s=0$,
and any expression in that ideal gives a preimage of the required
degree. By $\tau(ax^2)=\tau(a^4x)$, the first entry in
\eqref{eq:cubic} is
\[
 P=\sum_{i<j}(c_i d_j+c_j d_i)^4(X_i^2X_j+X_iX_j^2).
\]
At $w=(1,t,t^2)$ both $C$ and $D$ vanish, whereas
\begin{equation}\label{eq:test}
       P(w)=t(t+t^2)+t^4(t^2+t^4)+(t^4+t^5)=1 .
\end{equation}
The first two summands are both $t^2+t+1$, and the last is $1$.
This computation in the polynomial ring proves nonvanishing.

For a subgroup of rank two, repeat the calculation on its two
generators. If the resulting $C,D$ are independent over $K$, they
generate every polynomial of positive degree with zero constant term.
If dependent, the single determinant $c_1d_2+c_2d_1$ is zero.
In either case the class restricts to zero. Every proper subgroup
lies in one of rank two.
\end{proof}

For $\eps=0$ this is the toric code example of
Theorem~\ref{thm:toric}. Indeed the label group is
$V\oplus V^\vee$ for $V=K^2\simeq F^6$, with the ordinary
evaluation pairing giving the spin. It describes the center
$\cZ(\Vect_V)$ of the category of $V$-graded vector spaces, the
product of six copies of $\cZ(\Vect_{C_2})$.

\begin{corollary}\label{cor:extension}
For $V=F^6$ there is a homomorphism $C_2^3\to\BrPic(\Vect_V)$
that cannot be realized by a $C_2^3$-graded fusion category
extension of $\Vect_V$.
\end{corollary}
\begin{proof}
The identification of the Brauer--Picard group with the braided
autoequivalences of the center is induced by an equivalence at the
level of the corresponding categorical groups
\cite[Theorem~1.1 and Corollary~1.2]{ENO}. An extension would give
a coherent lift, contradicting Proposition~\ref{prop:cube}. Equivalently,
the first of the two obstructions in \cite[Theorem~1.3]{ENO}
is already nonzero.
\end{proof}

% small-rank.tex
\section{The dimension bound for binary labels}\label{sec:rank}

We next show that shrinking the label space in
Proposition~\ref{prop:cube} by even one binary coordinate always
kills the obstruction. The equality case will also matter for
theories with spins of order four.

\begin{theorem}\label{thm:rank}
Let $A$ be any finite dimensional $F[G]$-module with an invariant
binary quadratic form $q$, possibly degenerate.
If $G$ is cyclic or $G=C_2^2$, then $\kappa_A(q)=0$.
If $G=C_2^3$ and $\kappa_A(q)\ne0$, then $\dim A\ge12$.
At equality the fixed space has dimension three and $q$ vanishes
on it.
\end{theorem}

\subsection{Removing free summands}
The pairing of $H^3(G,A^\vee)$ with $H_3(G,A)$ over $F$ is perfect
by duality of the finite dimensional chain spaces in a bar resolution.
For $G$ cyclic the latter group is $A^G/N_GA$ by the periodic
resolution, with $N_G$ the sum of the group elements. Every class
thus comes from a trivial submodule. On that submodule $q$ has an
invariant bilinear lift, so the first connecting map vanishes.
Naturality proves the cyclic assertion.

Write $G=C_2^r$ and $T_i=g_i-1$ for an ordered system of generators.
The group algebra and its augmentation ideal are
\[
 R=F[T_1,\ldots,T_r]/(T_1^2,\ldots,T_r^2),
 \qquad I=(T_1,\ldots,T_r).
\]
If $T_1\cdots T_r a\ne0$, the map $R\to A$ sending $1$ to $a$
is injective. Every nonzero ideal contains the top monomial,
as is seen by multiplying a nonzero element by the complement
of a monomial of minimal degree in it. This copy of $R$ splits
off because the regular module is coinduced and hence injective.
On removing it the class is determined by the restriction of $q$
to the remaining summand. Indeed, the dual of the regular module
has no positive cohomology, and Proposition~\ref{prop:connecting}
applies to each inclusion, without any orthogonality hypothesis.
We can therefore suppose $I^rA=0$. If equality holds in the
dimension bound after restoring all summands, none were removed.

\subsection{A formula for short modules}
Assume $I^3A=0$ and write $B$ for the polarization of $q$.
Let $W$ be the radical of $B$ on $IA$. Each $T_i$ is self-adjoint
for $B$ since $g_i$ is an involution. Hence $I^2A$ is orthogonal
to $IA$ and is contained in $W$. Also $q(T_i a)=B(a,T_i a)$.
Applying this with $a\in IA$ and using mutual orthogonality shows
that $q$ vanishes on $I^2A$. The restriction $\lambda=q|_W$ is
linear. Choose vector space decompositions
\[
    A=V\oplus M\oplus W,\qquad IA=M\oplus W,\qquad B(V,M)=0 .
\]
The last condition can be arranged by adjusting a complement to
$IA$ using the nonsingular form $B_M=B|_M$. For $v\in V$ write
$T_i v=D_i v+E_i v$ in $M\oplus W$, and let
$\ell_i(v)=\lambda(E_i v)$.

For calculations with products of cyclic groups we use a tensor
product of integral periodic resolutions. The boundary out of
positive odd degree in factor $i$ is $g_i^{-1}-1$, and out of
positive even degree it is the norm $N_i$. A multi-index is
written as a sorted string, with the multiplicity of $i$ giving
the degree in factor $i$. The summand in direction $i$ has sign
$(-1)^{\sum_{j<i}n_j}$ in multidegree $(n_1,\ldots,n_r)$.
On chains with left coefficients we regard the resolution as a
right module by $p\cdot g=g^{-1}p$. Thus the odd boundary on
chains uses $g_i-1$. On cochains with values in functions, the odd
operator replaces the input by its image under $g_i$ and subtracts
the original value. Each direction occurs once, even for a repeated
index. The integral resolution is necessary at the $\Quad_4$ step.

\begin{lemma}\label{lem:short}
For $G=C_2^r$ and $I^3A=0$ a representative of $\kappa_A(q)$
has only the following possibly nonzero entries, for $i<j$:
\begin{align}
 \kappa_{iij}(a)=\kappa_{ijj}(a)&=S_{ij}(v,v), \qquad a=(v,m,w),
                \label{eq:short}\\
 S_{ij}(v,v')&=B_M(D_i v,D_j v')=B(T_iT_jv,v').\notag
\end{align}
Each $S_{ij}$ is symmetric, $S_{ij}=S_{ji}$ and $S_{ii}=0$.
\end{lemma}

\begin{proof}
Choose bilinear lifts $b_V,b_M$ of the two restricted forms and use
\[
 b(a,a')=b_V(v,v')+b_M(m,m')+B(v,w')+\lambda(w)\lambda(w').
\]
This has the required diagonal. In the first step of
\eqref{eq:stairs}, take the cochain in direction $i$ to be
\[
 U_i(a,a')=b_M(m',D_i v)+\ell_i(v)\lambda(w')+b'_i(v,v')
\]
for a suitable bilinear form $b'_i$. Indeed $T_i(m+w)\in I^2A$,
$\lambda$ kills this space, and
$B(v,T_i(m'+w'))=B_M(D_i v,m')$.
The first two terms and their transposes thus account
for all terms involving $m,w,m',w'$ in $g_i b+b$.
The remainder is alternating on $V$, so its strict upper triangle
serves as $b'_i$.

The change of $U_i$ under $g_j$ is
$b_M(D_jv',D_iv)+\ell_i(v)\ell_j(v')$. It depends only on $v,v'$.
In degree $ij$ for $i\ne j$ the two changes add, and the diagonal
of their sum is $B_M(D_i v,D_j v)$. In degree $ii$ the norm
gives just the change under $g_i$, again a form on $V$.
All quadratic refinements can therefore be taken on the trivial
quotient $A/IA$. In degree three only a norm acting on a mixed
entry can contribute. It doubles the refinement, so
\eqref{eq:twicer} gives \eqref{eq:short}. The assertions about
$S_{ij}$ follow from self-adjointness, commutation of the $T_i$
and $T_i^2=0$.
\end{proof}

For $r=2$, after removing free summands we have $I^2A=0$.
The lemma proves vanishing in this case.

\subsection{A form of degree seven}
Suppose $r=3$ and that a three-cycle pairs to $1$ with
\eqref{eq:short}. Write $v_{ijk}$ for the $V$-component of its
entry indexed by $ijk$, extending the notation by symmetry.
Projecting the boundary equation at $jk$ to $M$ gives
\begin{equation}\label{eq:cycles}
                       \sum_{i=1}^3 D_i v_{ijk}=0 .
\end{equation}
Put $S_1=S_{23}$, $S_2=S_{13}$ and $S_3=S_{12}$, and view them
as maps $V\to V^\vee$. Pair \eqref{eq:cycles} with $D_\ell v'$.
The term with $i=\ell$ vanishes. Relabeling the other two gives
\[
                  S_i v_{jkl}=S_j v_{ikl}\qquad(1\le i,j,k,l\le3).
\]
It follows that $S_i(v_{jkl},v_{mno})$ is symmetric in all seven
indices. The index $i$ can be exchanged with any index of the first
triple, and symmetry of $S_i$ allows the same exchanges with the
second triple.

Let $P=F[X_1,X_2,X_3]$, with homogeneous pieces $P_j$, and define
$v:P_3\to V$ by $v(X_iX_jX_k)=v_{ijk}$. We have obtained a well
defined linear functional
\[
 h:P_7\to F,\qquad h(X_i ab)=S_i(v(a),v(b))\qquad(a,b\in P_3).
\]
The pairing with the chosen cycle says exactly that
\begin{equation}\label{eq:dickson}
 h(\Delta)=1,\qquad
 \Delta=\sum_{(i,j,k)} X_i^4 X_j^2 X_k
       =\prod_{0\ne L\in P_1}L ,
\end{equation}
where the sum runs over the six permutations of $(1,2,3)$.
Indeed the entry $iij$ contributes $S_k(v_{iij},v_{iij})$.
For the factorization, the sum is the determinant with rows
$(X_i)_i,(X_i^2)_i,(X_i^4)_i$. Each nonzero binary linear form
divides the determinant, as can be seen by setting that form to
zero. The seven distinct factors exhaust the degree.

\begin{lemma}\label{lem:middle}
At least one of the forms $(a,b)\mapsto h(X_jab)$ on $P_3$, for
$j=2,3$, has rank at least three.
\end{lemma}
\begin{proof}
Fix $L=X_2$ or $X_3$ and put $f(a)=h(La)$ on $P_6$. Define a
homogeneous ideal by
\[
 J_i=\{a\in P_i:f(aP_{6-i})=0\}\quad (0\le i\le6),
 \qquad J_i=P_i\quad(i>6).
\]
Write $n_i=\dim(P_i/J_i)$. The induced pairings in complementary
degrees are perfect, so $n_i=n_{6-i}$.

If $n_i\le2$ for $i\ge2$, then $n_{i+1}\le2$. To see this, pass to
the leading monomial ideal in any monomial order. Row reduction
in each degree preserves the dimensions. All degree $i$ divisors of
a surviving monomial of degree $i+1$ must survive. A mixed monomial
is the least common multiple of two distinct such divisors, and
two distinct pure powers of degree $i$ have least common multiple
of degree $2i>i+1$. Thus either at most two pure powers extend, or
at most one pure power and one mixed monomial survive.

Suppose the two ranks in the lemma are at most two. For each $L$
we have $n_3\le2$, hence $n_1=n_5\le2$. Some nonzero linear
$L'$ satisfies $h(LL'P_5)=0$. If $L'\ne L$, this contradicts
\eqref{eq:dickson}. Consequently $h(X_2^2P_5)=h(X_3^2P_5)=0$.
Every term of $\Delta$ is divisible by $X_2^2$ or $X_3^2$, which
again contradicts \eqref{eq:dickson}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:rank}]
By \eqref{eq:short} both middle pairings in Lemma~\ref{lem:middle}
factor through $D_1 v$ on one side and through $I^2A$ on one side.
More explicitly, for $j=2,3$ and $\{1,j,k\}=\{1,2,3\}$,
\[
 h(X_jab)=B_M(D_1v(a),D_kv(b))=B(T_1T_kv(a),v(b)).
\]
It follows that $\dim V\ge\rank D_1\ge3$ and
$\dim W\ge\dim I^2A\ge3$. Since $D_1V$ is totally isotropic
for the nonsingular alternating pairing $B_M$, we have
$\dim M\ge6$. This proves the asserted bound $3+6+3=12$.

At equality $D_1$ is injective and $W=I^2A$ is fixed pointwise.
A fixed vector must have zero $V$-component. Its $M$-component
is orthogonal to every $D_i V$ by self-adjointness. These images
span $M$, since $IA=\sum_i T_i A$ and $I^2A\subset W$.
Thus $A^G=W$, and we have already seen that $q|_{I^2A}=0$.
\end{proof}

% ten.tex
\section{An action on ten binary coordinates}\label{sec:ten}

The lower bound in Theorem~\ref{thm:rank} depends on the fact
that all three generators are involutions. The next example uses
the norm of an element of order four in the periodic resolution.

\begin{proposition}\label{prop:ten}
The minus space of dimension ten admits a faithful isometric
action of $C_2^2\times C_4$ with nonzero obstruction. The group
fixes a totally singular space of dimension three pointwise.
\end{proposition}

\begin{proof}
Let $V=F^3$, $M=F^4$ and $A=V\oplus M\oplus V^\vee$. Write all
coordinates as columns and put
\[
 q(v,m,w)=v^{\mathsf t}w+q_M(m),\qquad
 q_M(a,b,c,d)=a^2+ab+b^2+cd .
\]
This is $H^4\perp D$. Let $B$ be the matrix of the polarization
of $q_M$. For $v=(x,y,z)^{\mathsf t}$ set
\[
 D_1v=\begin{pmatrix}x\\0\\0\\z\end{pmatrix},\qquad
 D_2v=\begin{pmatrix}0\\x\\0\\y\end{pmatrix},\qquad
 D_3v=\begin{pmatrix}y\\z\\x\\0\end{pmatrix},
\]
and take
\[
 E_1=\begin{pmatrix}1&1&0\\1&0&0\\0&0&0\end{pmatrix},\quad
 E_2=\begin{pmatrix}1&1&1\\1&0&0\\1&0&0\end{pmatrix},\quad
 E_3=\begin{pmatrix}0&1&1\\1&1&1\\1&0&1\end{pmatrix}.
\]
Define $g_i=1+T_i$ by
\begin{equation}\label{eq:tenmaps}
 T_i(v,m,w)=(0,D_i v,D_i^{\mathsf t}Bm+E_i v).
\end{equation}
The equations $v^{\mathsf t}E_i v=q_M(D_i v)$ give invariance of
$q$. The only possibly nonzero component of $T_iT_j$ is the last,
where its value is $D_i^{\mathsf t}BD_j v$. The forms
$(D_i v)^{\mathsf t}B D_jv'$ are
\begin{equation}\label{eq:tenmatrix}
\begin{array}{c|ccc}
 i\backslash j&1&2&3\\ \hline
 1&0&xx'&xz'+zx'\\
 2&xx'&0&xy'+yx'\\
 3&xz'+zx'&xy'+yx'&yz'+zy'.
\end{array}
\end{equation}
Thus the generators commute and have orders $2,2,4$, respectively.
The independence of the $D_i$ detects the three exponents modulo
two, and $T_3^2\ne0$ detects the remaining power. The action is
faithful and fixes $V^\vee$ pointwise.

Use the integral resolution of Section~\ref{sec:rank}. For
$s=(v,m,w)$ and $s'=(v',m',w')$ take
\[
 b(s,s')=b_M(m,m')+v^{\mathsf t}w',\qquad
 U_i(s,s')=b_M(m',D_i v)+b'_i(v,v').
\]
Here $b_M$ has diagonal $q_M$. As in Lemma~\ref{lem:short},
the terms involving $m,m'$ in $b(g_i s,g_i s')-b(s,s')$ are
$b_M(m',D_iv)+b_M(m,D_iv')$. Its remaining alternating form on
$V$ determines a choice of $b'_i$ by taking the strict upper part.
This calculation uses the odd boundary $g_i^{-1}-1$ on the left
resolution, so that the inputs to $b$ are acted on by $g_i$.

The mixed entry $ij$ of $d_G U$ is a form on $V$ with diagonal
$(D_i v)^{\mathsf t}B D_jv$. The norms in directions $1,2$ also
give forms on $V$. The norm in direction $3$ kills $U_3$, since
$g_3^2$ fixes the $v,m$ coordinates. Choose the refinements on
$V$. The norm in direction $3$ now multiplies by four and vanishes
in $\Z/4$. By \eqref{eq:twicer} and \eqref{eq:tenmatrix} the only
nonzero entries of the obstruction cochain are
\begin{equation}\label{eq:tenclass}
                  \kappa_{112}(s)=\kappa_{122}(s)=x .
\end{equation}

Let $e_1,e_2,e_3$ be the basis of $V$ viewed in $A$. Use the
three-chain with the following entries and zeros elsewhere:
\[
\begin{array}{c|cccccc}
       &111&112&113&123&222&223\\ \hline
 Z&e_1&e_1&e_2+e_3&e_2&e_1&e_3 .
\end{array}
\]
The odd boundary on coefficients is $T_i$. In directions $1,2$ the
even boundary is also $T_i$, while in direction $3$ it is $T_3^3=0$.
All entries of the boundary vanish by the four identities
\[
\begin{aligned}
 T_1e_1&=T_3e_2,& T_2e_1&=T_3e_3,\\
 T_1(e_2+e_3)&=T_2e_2,& T_1e_2&=T_2e_3,
\end{aligned}
\]
which follow from \eqref{eq:tenmaps}. For example the boundary at
$11$ is the sum of the first two equalities with all terms on the
left. The pairing with \eqref{eq:tenclass} is $1$, from the entry
$112$ alone.
\end{proof}

% lattice.tex
\section{Lifting a singular stabilizer}\label{sec:lattice}

We prove that \emph{every} isometry of the ten dimensional plus
space can be included in a single coherent action of its full
orthogonal group. The main step is to pass from a projective
orthogonal representation modulo four to a categorical action
after adding one hyperbolic plane.

\subsection{A lifting criterion}
Let $(U,q)$ be a nonsingular binary quadratic space, with polar
form $B$. On $A=U\perp H$ write $X=(x,a,c)$ and
$q_A^{\rm bin}(X)=q(x)+ac$. For a group $G\le O(U,q)$ the maps
\begin{equation}\label{eq:parabolic}
 \begin{split}
 T_z(x,a,c)&=(x+cz,\ a+B(x,z)+c q(z),\ c),\qquad z\in U,\\
 F_g(x,a,c)&=(gx,a,c),\qquad g\in G,
 \end{split}
\end{equation}
give the action of $U\rtimes G$. In fact $T_zT_w=T_{z+w}$
and $F_gT_z=T_{gz}F_g$. For $G=O(U,q)$ this is the full stabilizer
of $e=(0,1,0)$. An isometry fixing $e$ induces some $g$ on
$e^\perp/\langle e\rangle$. After removing $F_g$, the image of
$(0,0,1)$ has the form $(z,q(z),1)$. Pairing with this image
determines the remaining coordinate of each $(x,0,0)$, giving $T_z$.

Put $R=\Z/4$. A quadratic lift of $U$ consists of a free $R$-module
$L$ with $L/2L=U$ and a quadratic form $Q_L:L\to R$ reducing to
$q$. We require $Q_L(nv)=n^2 Q_L(v)$ and bilinearity of its
polarization $(\, ,\,)$. This use of $R$ concerns the coefficient
ring of a free module. The labels in \eqref{eq:parabolic} still
have exponent two.

\begin{lemma}\label{lem:lifting}
Suppose there are isometries $\widehat g$ of $(L,Q_L)$ reducing to
$g\in G$, with $\widehat 1=1$ and
\begin{equation}\label{eq:sign}
       \widehat g\,\widehat h=(-1)^{\epsilon(g,h)}\widehat{gh}.
\end{equation}
Then \eqref{eq:parabolic} lifts to a coherent action on the pointed
category with spins $(-1)^{q(x)+ac}$.
\end{lemma}

\begin{proof}
The sign exponent $\epsilon$ is a normalized cocycle with values
in $F$, by associativity. In dimension zero take $\epsilon=0$.
We give comparison maps for the three multiplication rules of
$U\rtimes G$. All their exponents will lie in $R$, with phase
$\ii$ raised to that exponent. In products of bits with elements
of $R$ we use the representatives $0,1$ of the bits.

Choose an $R$-bilinear form $J$ with $J(v,v)=Q_L(v)$ by taking the
diagonal values of $Q_L$ and the strict upper triangle of $(\, ,\,)$.
Write $b=J\bmod 2$. With $Y=(y,a',d)$ use the braiding
$(-1)^{b(x,y)+ad}$ and the trivial associator.
For input labels let the tensorators be signs with exponents
\begin{equation}\label{eq:paratens}
 \theta_{T_z}(X,Y)=c b(z,y),\qquad
 \theta_{F_g}(X,Y)=t_g(x,y),
 \qquad t_g+t_g^{\mathsf t}=b(g\,\cdot,g\,\cdot)+b .
\end{equation}
The form on the right is alternating, so we may take its strict
upper triangle for $t_g$. For $T_z$ the change in the braiding
exponent is $c b(z,y)+d b(z,x)$. This verifies the braiding
equations, and bilinearity verifies the tensor equations.
We write the same symbols for the functors and their label maps.

\smallskip
\noindent\emph{Corrections for the section.}
Choose $\tilde x\in L$ lifting each $x\in U$, with $\tilde0=0$.
Use $2L\simeq U$ to define
\[
 m(z,w)=\frac{\tilde z+\tilde w-\widetilde{z+w}}2,\qquad
 D_g(z)=\frac{\widehat g\tilde z-\widetilde{gz}}2 .
\]
Then $m$ is a symmetric normalized two-cocycle for the additive
group of $U$. Subtracting lifts in two different orders gives
\begin{align}
 D_g(z)+D_g(w)-D_g(z+w)&=g m(z,w)-m(gz,gw),\label{eq:carry1}\\
 gD_h(z)+D_g(hz)-D_{gh}(z)&=\epsilon(g,h)ghz.\label{eq:carry2}
\end{align}
The second identity uses the fact that the two signs in
\eqref{eq:sign} differ by $2$ in $R$.

Write $\Delta f(z,w,u)=f(z,w)+f(z+w,u)-f(z,w+u)-f(w,u)$.
Define
\[
        H(z,w)=J(\tilde z,\tilde w)+2b(z+w,m(z,w)).
\]
The following identities are in $R$:
\begin{align}
 H(z,z)&=Q_L(\tilde z),\label{eq:hdiag}\\
 H(z,w)-H(w,z)&=(\tilde z,\tilde w)-2J(\tilde w,\tilde z),\label{eq:hskew}\\
 \Delta H(z,w,u)&=2B(m(z,w),u).\label{eq:hcoc}
\end{align}
For the last one, the $J$ term contributes
$2b(m(z,w),u)+2b(z,m(w,u))$.
The other term contributes $2b(u,m(z,w))+2b(z,m(w,u))$ by
$\Delta m=0$. The two terms involving $m(w,u)$ cancel.

\smallskip
\noindent\emph{The mixed comparison.}
For $g\in G$ set
\begin{equation}\label{eq:rg}
 R_g(z,w)=H(gz,gw)-H(z,w)+2t_g(w,z)+2B(D_g(z),gw).
\end{equation}
We claim that $R_g$ is a symmetric two-cocycle with
$R_g(z,z)=2t_g(z,z)$. For symmetry, in \eqref{eq:hskew} the
change in the pairing after applying $g$ to the two labels is
\[
 -2B(D_g(z),gw)-2B(D_g(w),gz),
\]
by the isometry property of $\widehat g$.
The last term of \eqref{eq:rg} cancels this skew contribution and
\eqref{eq:paratens} cancels the remaining contribution from $J$.
By \eqref{eq:hcoc} the difference of the first two terms of
\eqref{eq:rg} under $\Delta$ is
$2B(m(gz,gw)-gm(z,w),gu)$.
The last term gives the same element of order dividing two by
\eqref{eq:carry1}, and the bilinear term has difference zero.
Finally $Q_L(\widetilde{gz}+2v)=Q_L(\widetilde{gz})+
2(\widetilde{gz},v)$ since $Q_L(2v)=0$. Thus \eqref{eq:hdiag} gives
$H(gz,gz)-H(z,z)=-2B(D_g(z),gz)$, proving the claim.

It follows that we can choose $K_g:U\to R$ with
\begin{equation}\label{eq:kg}
 \partial K_g=R_g,\qquad K_g(z)\bmod2=t_g(z,z),\qquad K_1=0 .
\end{equation}
Indeed the extension on $R\times U$ with addition
$(a,z)+(b,w)=(a+b+R_g(z,w),z+w)$ is abelian. Each basis vector
has a lift of order two since the diagonal of $R_g$ is even.
These lifts give a section of the form $z\mapsto(K_g(z),z)$.
Evaluating $\partial K_g$ at $(z,z)$ proves the parity formula.

Set
\begin{equation}\label{eq:pgh}
 P_{g,h}(x)=K_h(x)+K_g(hx)-K_{gh}(x)+2\epsilon(g,h)q(x).
\end{equation}
With $S_{g,h}(x,y)=t_h(x,y)+t_g(hx,hy)+t_{gh}(x,y)$ we have
\begin{align}
 \partial P_{g,h}(x,y)&=2S_{g,h}(x,y),\label{eq:psym}\\
 P_{g,h}(kx)+P_{gh,k}(x)&=P_{h,k}(x)+P_{g,hk}(x).\label{eq:pcoc}
\end{align}
Indeed, in the first identity the terms in $H$ telescope. The terms
in $D$ give $2\epsilon(g,h)B(x,y)$ by \eqref{eq:carry2} and cancel
the polarization of the last summand of \eqref{eq:pgh}. The remaining
terms give $2S_{g,h}(y,x)$, which equals $2S_{g,h}(x,y)$ by
\eqref{eq:paratens}. For the second identity, the $K$ terms
telescope, $q$ is invariant and $\epsilon$ is a cocycle.

\smallskip
\noindent\emph{The three relations.}
Use the following exponents on the input $X$:
\begin{equation}\label{eq:relations}
\begin{array}{ll}
 T_zT_w\to T_{z+w}
   &r_{z,w}(X)=cH(z,w)+2B(m(z,w),x),\\
 F_gT_z\to T_{gz}F_g
   &\ell_{g,z}(X)=2c\,t_g(x,z)+cK_g(z)+2B(D_g(z),gx),\\
 F_gF_h\to F_{gh}
   &p_{g,h}(X)=P_{g,h}(x)+2a\epsilon(g,h).
\end{array}
\end{equation}
For two words with the same permutation, monoidality requires
the polarization of the comparison exponent to equal twice the
sum of their tensorator exponents in $F$, by \eqref{eq:mono}.
In the first and last rows the required values are $2cd\,b(z,w)$
and $2S_{g,h}(x,y)$. These follow from $H(z,w)\bmod2=b(z,w)$
and \eqref{eq:psym}. In the middle row, expanding
$t_g(x+cz,y+dz)$ shows that the sum of the tensorator exponents is
\[
              d\,t_g(x,z)+c\,t_g(y,z)+cd\,t_g(z,z).
\]
Twice this expression is the polarization of $\ell_{g,z}$ by
\eqref{eq:kg}. In particular the term $2a\epsilon$ is invisible
to monoidality. Its role is in composition.

\smallskip
\noindent\emph{The four overlaps.}
A comparison inside a word is evaluated on the input changed by
the suffix on its right. All functors act trivially on scalars.
We check both ways to start a reduction at overlapping positions.

For $T_zT_wT_u$ the difference of exponents is
\[
 r_{z,w}(T_uX)+r_{z+w,u}(X)-r_{w,u}(X)-r_{z,w+u}(X).
\]
The terms in $x$ cancel by $\Delta m=0$. What remains is zero by
\eqref{eq:hcoc}, since it equals $c\Delta H(z,w,u)+2cB(m(z,w),u)$.

For $F_gT_zT_w$ the required identity is
\[
 \ell_{g,z}(T_wX)+\ell_{g,w}(X)+r_{gz,gw}(F_gX)
             =r_{z,w}(X)+\ell_{g,z+w}(X).
\]
The $x$ terms cancel by \eqref{eq:carry1} and bilinearity.
The difference is now $c(R_g(z,w)-\partial K_g(z,w))=0$.

For $F_gF_hT_z$ we need
\[
 p_{g,h}(T_zX)+\ell_{gh,z}(X)
    =\ell_{h,z}(X)+\ell_{g,hz}(F_hX)+p_{g,h}(X).
\]
By \eqref{eq:psym} and \eqref{eq:parabolic}, the change in $p$ is
\[
 cP_{g,h}(z)+2cS_{g,h}(x,z)
      +2\epsilon(g,h)\big(B(x,z)+c q(z)\big).
\]
By \eqref{eq:carry2}, the two $\ell$ terms on the right minus
$\ell_{gh,z}(X)$ give
\[
 c\big(K_h(z)+K_g(hz)-K_{gh}(z)\big)
        +2cS_{g,h}(x,z)+2\epsilon(g,h)B(x,z).
\]
These are equal by \eqref{eq:pgh}. Thus the coordinate $a$ on the
added hyperbolic plane accounts precisely for the sign in the
projective lift.

For $F_gF_hF_k$ the equality follows from \eqref{eq:pcoc} and the
cocycle identity for $\epsilon$. The identity letters $T_0,F_1$
can be deleted with trivial phase by normalization.

Multiplying two letters of the same type shortens a word. Moving
an $F$ past a $T$ decreases the number of pairs in which an $F$
precedes a $T$, with length unchanged. Every reduction therefore
terminates at the unique normal form $T_z F_g$, allowing missing
identity letters. Disjoint reductions commute since they preserve
the label maps of the affected subwords. The four overlap equalities
remain valid inside any larger word. Induction on length and then on
the number of such pairs shows that the comparison to normal form
is independent of the reduction path. Taking normal forms for the
functors and reducing concatenations for their comparisons now gives
\eqref{eq:assocG}.
\end{proof}

\subsection{The eight dimensional quotient of the lattice}
We recall the classical reduction of the $E_8$ lattice
\cite[Example~7.3]{Conrad}, including the kernel computation
that accounts for the sign in \eqref{eq:sign}. In
$\R^8$ with its usual inner product put
\[
 D_8^{\rm lat}=\{v\in\Z^8:\textstyle\sum_i v_i\equiv0\pmod2\},
 \qquad h=\tfrac12(1,\ldots,1),\qquad
 \Lambda=D_8^{\rm lat}+\Z h .
\]
This lattice is even and integral since $2h\in D_8^{\rm lat}$,
$(h,h)=2$ and $(h,D_8^{\rm lat})\subset\Z$. The two indices of
$D_8^{\rm lat}$ in $\Z^8$ and in $\Lambda$ are both two, so
$\Lambda$ is unimodular. The form $(v,v)/2$ descends modulo
four to $L=\Lambda/4\Lambda$ and modulo two to $U=\Lambda/2\Lambda$.

The binary space $U$ is nonsingular and hyperbolic. Indeed the
following vectors give a totally singular space of dimension four:
\[
\begin{array}{cc}
 (1,1,1,1,0,0,0,0), & (1,1,0,0,1,1,0,0),\\
 (1,0,1,0,1,0,1,0), & 2e_1 .
\end{array}
\]
Their squared lengths are four and their pairings are even. In
$2\Lambda$ all coordinates have the same parity. Since the last
entry is zero, looking at positions $4,6,7$ proves that the first
three coefficients in a binary relation vanish. Also $e_1\notin
\Lambda$.

\begin{lemma}\label{lem:eight}
Reduction induces $O(\Lambda)/\{\pm1\}\simeq O(U,q)$.
\end{lemma}
\begin{proof}
The $240$ roots of squared length two are the $112$ vectors
$\pm e_i\pm e_j$ for $i<j$ and the $128$ half-integral vectors
with entries $\pm1/2$ and an even number of minus signs.
Two roots congruent modulo $2\Lambda$ agree up to sign. A nonzero
vector in $2\Lambda$ has squared length at least eight, and two
distinct roots can be that far apart only if opposite. By
\eqref{eq:singular-count} there are exactly $120$ nonsingular
vectors of $U$, so each has a root lift. Reflection in a root
$r$ is integral and reduces to the orthogonal transvection
$\tau_v(x)=x+B(x,v)v$ at $v=r\bmod 2\Lambda$.

These transvections generate the orthogonal group. First, they
act transitively on nonsingular vectors. For $B(a,b)=1$ use
$\tau_{a+b}$ to send $a$ to $b$. For distinct perpendicular $a,b$
choose $c$ with $B(a,c)=B(b,c)=1$ and $q(c)=1$. Such $c$ exists
because the direction space of the two affine equations has polar
rank four, so $q$ varies on their solution set. Now go via $c$.
Next, in the stabilizer of a nonsingular $v$ consider the symplectic
quotient $v^\perp/\langle v\rangle$. Every nonzero class has a unique
nonsingular representative $w$, so its symplectic transvection lifts
to $\tau_w$. An element in the kernel fixes $v^\perp$ pointwise for
the same reason. On a partner pairing to one with $v$ it can only
add a multiple of $v$. The kernel is therefore $\{1,\tau_v\}$.

For completeness, symplectic transvections over $F$ act transitively
on nonzero vectors by the same argument with no condition on $q(c)$.
Once $x$ is fixed, partners $y,y'$ pairing to one with $x$ can be
matched by a transvection at $y+y'$ if $B(y,y')=1$. Otherwise, if
distinct, use $y+x$ as an intermediate partner. These steps fix $x$.
Induction on the perpendicular space of a matched pair proves
generation of the symplectic group and hence the surjectivity asserted
above.

An integral isometry in the kernel of reduction sends every root to
itself up to sign. The roots $e_i-e_{i+1}$ for $1\le i\le7$, together
with $e_7+e_8$, span $\R^8$ and have connected graph under
nonorthogonality. Preservation of the pairings forces all their
signs to agree.
\end{proof}

\begin{proposition}\label{prop:plus}
The universal class of the ten dimensional plus space vanishes.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:eight} choose lifts of $O(U,q)$ to the isometries
of $\Lambda$. Their reductions modulo four satisfy \eqref{eq:sign}.
Lemma~\ref{lem:lifting} gives vanishing on the stabilizer of a nonzero
singular vector of $U\perp H$. Its index is
$2^9+2^4-1=527$ by \eqref{eq:singular-count}. Corestriction after
restriction is multiplication by this index. Since the coefficients
have exponent two, restriction is injective.
\end{proof}

\begin{corollary}\label{cor:real}
For a nonsingular binary quadratic space the class of the full
orthogonal group is nonzero exactly in minus type of dimension ten
and in both types of every even dimension at least twelve.
\end{corollary}
\begin{proof}
Every space of dimension at most eight is an orthogonal summand
of $H^5$, since the complement can have either sign. Use
Proposition~\ref{prop:plus} and Lemma~\ref{lem:sum}. Every space
of even dimension at least twelve contains the ten dimensional
minus space, so Proposition~\ref{prop:ten} and the same lemma prove
the other direction.
\end{proof}

\subsection{A consequence for reduction modulo four}
The lifting criterion also gives an equivalence for the full group.
By a projective section we mean a section with values in the
quotient of the group of isometries over $\Z/4$ by the two scalar
signs.

\begin{corollary}\label{cor:projective}
Let $(L,Q_L)$ be any quadratic lift of a nonsingular binary space
$(U,q)$. The reduction
\[
       O(L,Q_L)/\{\pm1\}\longrightarrow O(U,q)
\]
admits a group section if and only if the universal obstruction on
$U\perp H$ is zero. Equivalently, $\dim U\le6$ or $\dim U=8$ and
$U$ has plus type.
\end{corollary}
\begin{proof}
For positive dimension a section gives the sign rule
\eqref{eq:sign}. Apply Lemma~\ref{lem:lifting} and odd index
restriction as in Proposition~\ref{prop:plus}. The zero dimensional
case is immediate. Corollary~\ref{cor:real} gives the indicated list.

Conversely, any two quadratic lifts of the same space are isometric
by a map inducing the identity modulo two. To see this, use bases
lifting the same binary basis. The forms differ by $2k(\bar v)$,
where $k$ is a binary quadratic form and $\bar v=v\bmod 2$.
Write $k(x)=B(x,Dx)$ using a bilinear lift and the nonsingularity
of $B$. Lifting the matrix $D$ arbitrarily, we have
\[
        Q_L((1+2D)v)=Q_L(v)+2B(\bar v,D\bar v).
\]
Thus it suffices to construct one lift. In dimension eight of plus
type use Lemma~\ref{lem:eight}. In the smaller dimensions write
$H^4=U\perp U'$ and take the orthogonal sum of lifts of the two
summands. Restrict the projective section in dimension eight to
the isometries $g\oplus1$. The two off-diagonal blocks of every
representative are divisible by two. Their products vanish modulo
four and their contributions to the quadratic forms vanish as well.
The first diagonal blocks are therefore isometries lifting $g$ and
multiply up to the same signs. This gives the desired section.
\end{proof}

\begin{remark}\label{rem:sign}
In dimensions at most six one can even remove the signs.
The other diagonal blocks are $1+2D_g$ on the nonzero complement.
The product rule gives
$D_g+D_h-D_{gh}=\epsilon(g,h)I$ over $F$. Taking one diagonal
entry expresses the sign cocycle as a coboundary.
\end{remark}

\begin{remark}\label{rem:adjoint}
The quotient in Corollary~\ref{cor:projective} is taken on matrix
groups. There is a related consequence for connected adjoint groups.
The split spaces of dimensions six and eight give sections for
reduction of the split adjoint groups of types $A_3=D_3$ and $D_4$
over $\Z/4$. Indeed the Dickson morphism commutes with reduction,
so the projective sections restrict to $\mathbf{SO}(F)$ with
values in $\mathbf{SO}(R)/\{\pm1\}$.
Compose with the natural injection into $\mathbf{PSO}(R)$.
Over $F$ the map $\mathbf{SO}(F)\to\mathbf{PSO}(F)$ is an
isomorphism since the center is $\mu_2$ and both $\mu_2(F)$ and
$F^\times/F^{\times2}$ are trivial
\cite[Theorem~1.7 and Example~5.6]{ConradO}.
These two split cases are absent from the list in
\cite[Theorem~4.5]{Vasiu}. The exceptional behavior of the
$E_8$ example and the issue for $\mathbf{PGL}_4$ were already
pointed out by Rains, as reported by Landesman~\cite{Landesman}.
\end{remark}

% small-groups.tex
\section{Fixing the symmetry group}\label{sec:groups}

Here we fix a finite group $G$ of order $n$ and allow the metric
group to vary. We will test all such label actions on a single
integral lattice. The test gives an obstruction of order at most
two, even when the labels have large exponent.

\subsection{The lattice that represents three-cycles}
Take the beginning of a resolution by finite free left
$\Z[G]$-modules,
\[
 P_3\xrightarrow{d_3}P_2\longrightarrow P_1\longrightarrow
 P_0=\Z[G]\longrightarrow\Z\longrightarrow0,
\]
ending in the augmentation. Put $L=\ker d_3$, $W=L^*$, where
$^*$ is the integral dual with the contragredient action. Then
$W=\operatorname{coker}(d_3^*)$ since the images of the
differentials are free over $\Z$. As before put $p\cdot g=g^{-1}p$.
The natural isomorphism
\[
 P_i\otimes_{\Z[G]}A\xrightarrow{\ \sim\ }\Hom_G(P_i^*,A),\qquad
 p\otimes a\longmapsto
 \left(\lambda\longmapsto\sum_{g\in G}\lambda(gp)\,ga\right)
\]
can be checked on one regular summand by evaluating at the coefficient
of the identity. It commutes with the differentials. Thus every
three-cycle is obtained from the cycle corresponding to
$P_3^*\to W$ by a $G$-map $f:W\to A$. As $\T$ is divisible, dualizing
the chain complex into $\T$ gives
\begin{equation}\label{eq:duality}
 H^3(G,A^\vee)=\Hom(H_3(G,A),\T).
\end{equation}
In particular the maps induced by precomposition of characters
with all such $f$ jointly detect $O_3(\rho)$.

\begin{lemma}\label{lem:universalcycle}
On $W$ the pullback of $O_3(\rho)$ can be computed using the zero
associator and any biadditive braiding $b_0:W\times W\to\T$ with
diagonal $q_A f$.
\end{lemma}
\begin{proof}
Pull back all the scalar equations of Section~\ref{sec:coherence}.
These make sense on the free abelian group $W$. We check the change
of phases explicitly. Present $A=L_0/D$ in cyclic coordinates
and lift $f$ to an additive map $U:W\to L_0$. No equivariance
of $U$ is required. On $L_0$ take an upper triangular bilinear
form $b$ with values in $\T$, using the values of $q_A$ on the
generators on the diagonal and their polar pairings above it.
Then $b(D,D)=0$ and $(b+b^{\mathsf t})(D,L_0)=0$. Indeed the
diagonal at a generator of order $d$ is killed by both $d^2$ and
$2d$, and each mixed entry by both cyclic orders. For a section
$s:A\to L_0$ with $s(0)=0$ one may take
\begin{equation}\label{eq:sections}
 R(x,y)=b(sx,sy),\qquad
 \omega(x,y,z)=b(sx,sy+sz-s(y+z)).
\end{equation}
These formulas follow from the tensor product of arrows in
Section~\ref{subsec:strict}.

The difference $b(U\,\cdot,U\,\cdot)-b_0$ is alternating.
Choose a bilinear $T$ with this skew part by taking the strict
upper triangle. Put $\ell(v)=Uv-s(fv)$ and
$h(u,v)=T(u,v)-b(Uu,\ell(v))$.
Since $\ell(v)\in D$ and
$\ell(v+w)-\ell(v)-\ell(w)=s(fv)+s(fw)-s(fv+fw)$, expansion gives
\[
        h-h^{\mathsf t}=f^*R-b_0,\qquad d_W h=-f^*\omega .
\]
These are \eqref{eq:braid}--\eqref{eq:assoc} for the identity
on labels with tensor structure $h$, from the model with braiding
$b_0$ to the pulled back model. After this change any two choices
of tensorator for a given $g$ differ by a symmetric two-cocycle
on $W$. It is a coboundary, since the associated abelian extension
splits by lifting a basis. Thus the comparison of choices following
\eqref{eq:assocG} applies here as well.
\end{proof}

\subsection{A criterion over the binary field}
Put $S=\Sym^2 L$ and $V=L/2L$. Use the following exact sequence
of $F[G]$-modules:
\begin{equation}\label{eq:binarysequence}
 0\longrightarrow V\xrightarrow{\ v\mapsto v^2\ }\Sym^2 V
    \xrightarrow{\ j\ } V\otimes V
    \xrightarrow{\ \pi\ }\Sym^2 V\longrightarrow0.
\end{equation}
Here $j(uv)=u\otimes v+v\otimes u$ and $\pi$ is the quotient.
Exactness follows on a basis including the square monomials.
Break the sequence at $\im j$ and denote the composite of the
two connecting maps, starting from the right, by $\delta$. Define
\begin{equation}\label{eq:universal}
 \Xi_G:H^1(G,S)\xrightarrow{\bmod 2}H^1(G,\Sym^2 V)
          \xrightarrow{\ \delta\ }H^3(G,V)\simeq F[n].
\end{equation}
Here $F[n]$ denotes the subgroup killed by $n$.

\begin{proposition}\label{prop:universal}
Every class $O_3(\rho)$ considered in this paper is killed by two.
There is a finite metric group with a $G$-action of nonzero
obstruction if and only if $\Xi_G\ne0$. If $2^a$ is the largest
power of two dividing $n$, any nonzero result can be realized on
the hyperbolic metric group of $B=W/2^aW$, by an action preserving
$0\oplus B^\vee$.
\end{proposition}

\begin{proof}
For any trivial coefficient group $D$ the resolution gives
\begin{equation}\label{eq:trivcoeff}
                     H^3(G,L\otimes D)\simeq D[n].
\end{equation}
Indeed tensoring by $D$ preserves exactness since all the integral
images are free abelian. Each $P_i\otimes D$ has zero higher
cohomology. With $I$ the augmentation ideal, dimension shifting
leaves $(I\otimes D)^G$ modulo the image of $(P_1\otimes D)^G$.
This image is zero, as the sum of a regular orbit maps to the
group norm times an element of augmentation zero. The numerator
consists of the constant coefficients $x$ with $nx=0$. In particular
$F\hookrightarrow\T$, $1\mapsto1/2$, induces an injection from
$H^3(G,V)$ to $H^3(G,W^\vee)$, where $W^\vee=\Hom(W,\T)$.

A quadratic function $q:W\to\T$ is an element of $S\otimes\T$,
specified by its diagonal coefficients and the polar values on
distinct basis vectors. Suppose it is invariant. Lift its
coefficients to a real quadratic form $Q$ and take a real bilinear
form $D$ with diagonal $Q$. The cocycle $z=d_GQ$ is integral.
For each $g$ choose an integral bilinear form $E_g$ of diagonal
$z_g$. In output labels use braiding $b_0=D\bmod1$ and tensorators
\[
        T=\tfrac12(E-d_GD)\pmod1,\qquad
        d_GT=\tfrac12d_GE\pmod1 .
\]
The difference $E-d_GD$ is alternating, so
$T-T^{\mathsf t}=-d_G b_0$ as required by \eqref{eq:braid}.
Also $d_GE$ is integral alternating. Its reduction modulo two
represents the first connecting class in \eqref{eq:binarysequence}.
Choose $R_{g,h}\in\Sym^2 V$ with $j(R)=d_GE\bmod2$.
The phase $R/2$, evaluated on $W/2W$, satisfies \eqref{eq:mono}
in output labels because its polarization is $-d_GT=d_GT$.
The defect $d_GR$ consists of squares of linear forms. Their
values as functions over $F$ agree with those of the linear forms
themselves. Thus the defect class is exactly the image of
$\Xi_G([z])$ under the injection just proved.

Apply this calculation to $q=q_A f$ in Lemma~\ref{lem:universalcycle}.
All the resulting classes are killed by two, so \eqref{eq:duality}
gives $2O_3(\rho)=0$. The same argument proves vanishing for all
label actions if $\Xi_G=0$.

Conversely, take an integral cocycle $z$ with $\Xi_G([z])\ne0$.
We can take $Q=-n^{-1}\sum_g z_g$, since the cocycle equation
gives $d_G Q=z$. Reduce $Q$ modulo one and retain its $2$-primary
part. This leaves the defect class unchanged. Indeed it is additive
in the quadratic function by the preceding calculation, and the
odd part has invariant bilinear lift given by half its polarization
in the odd torsion. The remaining polynomial has coefficients
killed by $2^a$. It descends to a quadratic function $q_B$ on
$B=W/2^aW$ with a biadditive lift $b_B$ given by an upper triangular
matrix.

Give $B\oplus B^\vee$ the diagonal action and the quadratic function
\[
                   (x,\lambda)\longmapsto q_B(x)+\lambda(x).
\]
This is a metric group, isometric to the usual hyperbolic one by
$(x,\lambda)\mapsto(x,\lambda+b_B(x,-))$. Using the biadditive
braiding $b_B(x,y)+\lambda(y)$ and pulling the phases back along
$w\mapsto(\bar w,0)$ recovers the nonzero class on $W$. Thus the
finite action has nonzero obstruction. Transport by the isometry
preserves the subgroup $0\oplus B^\vee$.
\end{proof}

For the normalized bar resolution the free ranks are $(n-1)^i$,
so the alternating sum gives $\rank W=(n-1)^4$. If $\Xi_G\ne0$,
then $n$ is even by \eqref{eq:trivcoeff} and $n>2$ by the cyclic
case below. For $g\ne1$ choose $x\notin\{1,g\}$. The coefficient
of $[x|x|x]$ in $d_4[x|x|x|x]$ modulo two is $1+x$ in $F[G]$.
The middle terms contain $x^2$ or are degenerate. Multiplication
by $g$ changes this coefficient, so $G$ acts faithfully on $V$,
on $W/2W$ by duality and hence on $B$. Thus the construction gives
a faithful action on the labels of the ordinary quantum double
$\cZ(\Vect_B)$, preserving its Lagrangian subgroup $0\oplus B^\vee$.

Equation~\eqref{eq:universal} is a finite test from the multiplication
table of $G$. Find integral generators of the kernel of the first
cochain differential with coefficients in $S$, for instance by Smith
normal form. Reduce these generators modulo two and use triangular
lifts in \eqref{eq:binarysequence} to compute the two connecting maps.
Test the resulting cocycles for membership in the image of the second
differential over $F$. Only reductions of integral cocycles enter
this test. Write $\pi:L\otimes L\to S$ for the integral quotient
map. A sufficient condition for vanishing is the surjectivity of
\begin{equation}\label{eq:tensorsurj}
 H^1(G,L\otimes L)\xrightarrow{\ \pi_*\ }H^1(G,S),
\end{equation}
since the reduction of any class in the image already lifts
through the last arrow of \eqref{eq:binarysequence}.

\subsection{Subgroups and vanishing}
The existence of a nonzero example passes from $J\le G$ to $G$.
Given a $J$-action on a metric group, take one orthogonal copy
per left coset of $J$. Choose representatives including $1$.
If $gu=u'h$ with $h\in J$, act from the $u$-copy to the $u'$-copy
by $h$. This gives a $G$-action. On restriction to $J$ the
identity copy and its orthogonal complement are stable, so
Lemma~\ref{lem:sum} detects the original obstruction. Conversely
a nonzero class restricts nontrivially to a Sylow $2$-subgroup,
since corestriction multiplies it by the odd index and it is
killed by two. In particular, a group containing $C_2^3$ has a
nonzero example by Proposition~\ref{prop:cube}.

\begin{theorem}\label{thm:families}
If a Sylow $2$-subgroup of $G$ is abelian on at most two generators,
dihedral or generalized quaternion, all actions of $G$ on finite
metric groups have zero obstruction.
\end{theorem}

For a $2$-group $G$ the group $H^1(G,S)$ is a finite $2$-group.
Its subgroup killed by two is $(S/2S)^G/(S^G/2S^G)$ by the exact
sequence for multiplication by two. Thus
\begin{equation}\label{eq:dimtest}
 \dim_F H^1(G,S)[2]=
 \dim_F\big(\Sym^2(L/2L)\big)^G-
 \dim_\Q\big(\Sym^2(L\otimes\Q)\big)^G .
\end{equation}
Equality of the invariant dimensions suffices for vanishing.
This test is independent of the resolution, even if we allow
arbitrary finite free rank in degree zero. Repeated application
of Schanuel's lemma identifies the two kernels after adding free
summands. Adding a free module $P$ to $L$ adds $P\otimes L$ and
$\Sym^2 P$ to $S$. The first is free for the diagonal action, and
the second is a permutation lattice. Both have zero first cohomology,
the latter by Shapiro's lemma and $\Hom(J,\Z)=0$ for finite $J$.

\begin{proof}[Proof of Theorem~\ref{thm:families}]
We can assume $G$ is a $2$-group. For a cyclic group the
integral periodic resolution gives $L=\Z$ with trivial action.
For a generalized quaternion group of order $2^a$, $a\ge3$,
realize $G$ in the unit quaternions with generators
$\exp(2\pi i/2^{a-1})$ and $j$. Its convex hull in $\R^4$ contains
the origin in its interior, since $G$ contains
$\{\pm1,\pm i,\pm j,\pm k\}$. Left multiplication acts freely on
the boundary and preserves orientation. The augmented chains of
the barycentric subdivision give free integral $G$-modules, since
an element stabilizing a simplex would fix its barycenter. The
boundary is a three-sphere, so these chains give the resolution
through degree three with $L=H_3(S^3,\Z)=\Z$ trivial.
In both cases $H^1(G,S)=0$.

For $C_m\times C_2$ with $m\ge2$ and the dihedral group of
order $2m$ with $m\ge4$, where $m$ is a power of two,
Appendix~\ref{sec:appendix} gives $H^1(G,S)=0$ by counting
orbit sums.
For $C_m\times C_l$ with $m\ge l\ge4$ powers of two, the two
dimensions in \eqref{eq:dimtest} differ by three. We prove
\eqref{eq:tensorsurj} in Appendix~\ref{sec:abapp}.
\end{proof}

\begin{corollary}\label{prop:order}
If an action on a finite metric group has nonzero obstruction and
the Sylow $2$-subgroups have order at most eight, then they are
isomorphic to $C_2^3$. For a nonsingular binary quadratic space
this requires dimension at least twelve. In dimension twelve
the fixed space of each such subgroup is totally singular.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:families} covers every other $2$-group of order
at most eight. In the binary case apply Theorem~\ref{thm:rank}
to the restriction to each Sylow $2$-subgroup.
\end{proof}

For abelian Sylow $2$-subgroups, more than two generators are
needed exactly when the subgroup contains $C_2^3$. This proves
Theorem~\ref{thm:symmetry} apart from the final assertion,
proved in Section~\ref{sec:infinite}.

% arbitrary-labels.tex
\section{Three involutions on labels of arbitrary order}\label{sec:edges}

For $C_2^3$ the bound of twelve binary coordinates survives even
when fusion can have higher order. The proof will use a binary
form on the lattice from Section~\ref{sec:groups}. This form need
not descend to the binary quotient of the label group.

\begin{theorem}\label{thm:4096}
If $G=C_2^3$ acts on a finite metric group and $O_3(\rho)\ne0$,
then $4096\mid |A|$. This is sharp both for elementary abelian
$2$-groups of labels and for label groups of exponent four.
\end{theorem}

\subsection{A binary form on the lattice}
By Lemma~\ref{lem:sum} we may assume $A=A_2$.
Use the integral tensor product of the three periodic resolutions.
Keep $L,W,S$ from Section~\ref{sec:groups}. Denote the components
of the universal three-cycle by $z_{ijk}\in W$, indexed as in
Section~\ref{sec:rank} and extended by symmetry. These are the
images of the duals of the free generators, and generate $W$ as
a $\Z[G]$-module. Choose $f:W\to A$ taking this cycle to one
on which $O_3(\rho)$ has nonzero pairing.

For $J=C_2^2$ of index two in $G$ we have $H^1(J,S)=0$ by
Appendix~\ref{sec:appendix} at $m=2$ and the independence of
resolution following \eqref{eq:dimtest}. Transfer gives
$2H^1(G,S)=0$. Thus $2q_A f$ lifts to an invariant real form by
the cohomology sequence of $0\to S\to S\otimes\R\to S\otimes\T
\to0$. Halving this lift gives an invariant real quadratic form
$Q_0$ with
\begin{equation}\label{eq:half}
       q_A f=Q_0+\tfrac12 q'\pmod1,
        \qquad q':\bar W=W/2W\longrightarrow F .
\end{equation}
Indeed the remaining coefficients are killed by two, so they
give an invariant binary quadratic form. Half the polarization
of $Q_0$ supplies an invariant bilinear lift of its contribution.
Pull back the cochains in the proof of
Proposition~\ref{prop:connecting} along $W\to\bar W$ and add this
invariant bilinear lift to the braiding. This changes neither the
tensorators nor the defect. By Lemma~\ref{lem:universalcycle} the
resulting defect pairs nontrivially with the universal cycle.
Hence $\kappa_{\bar W}(q')$ pairs to one with its reduction,
even if $q'$ is degenerate.

Put $P=F[X_1,X_2,X_3]$, now using $P_j$ for its homogeneous pieces.
Write $z:P_3\to\bar W$ for the linear map sending $X_iX_jX_k$
to the reduction of $z_{ijk}$. The cube of the augmentation ideal
kills $\bar W$. Indeed, to see this for $z_{ijk}$, multiply the
boundary equation $\sum_l(g_l-1)z_{ljk}=0$ modulo two by the
two factors $g_l-1$ with $l\ne i$. This leaves just the product
of all three factors on $z_{ijk}$. Hence the argument leading to
\eqref{eq:dickson} gives a functional $h:P_7\to F$ satisfying
$h(\Delta)=1$ and
\begin{equation}\label{eq:hgeneral}
 h(X_i ab)=B_{q'}\big((g_j-1)(g_k-1)z(a),z(b)\big),
 \qquad a,b\in P_3,\quad\{i,j,k\}=\{1,2,3\}.
\end{equation}
Here $B_{q'}$ denotes polarization. In \eqref{eq:short} the two
inputs may be taken before projection to the top quotient, since
the product of two differences kills the augmentation submodule
and has image orthogonal to it.

\subsection{Pairings from signed sums}
Identify $P_1$ with $\Hom(G,F)$ by the chosen generators. For
$\alpha\in P_1$ set
\[
 K_\alpha=\langle xy(x+y+\alpha):x,y\in P_1\rangle\subset P_3,
 \qquad N_\alpha=\sum_{g\in G}(-1)^{\alpha(g)}g .
\]
For each $a\in K_\alpha$ there is $u\in W$ reducing to $z(a)$
with $N_\alpha u=0$. By bilinearity in $x,y$ it suffices to take
$x=X_i$, $y=X_j$. Multiply the integral boundary equation at $ij$
by $N_\alpha$. Its coefficient in direction $k$ is, up to the
tensor sign, $g_k-1$ if the multiplicity of $k$ in $ij$ is even
and $g_k+1$ otherwise. Evaluation at $\alpha$ gives $0$ or $\pm2$.
Divide by two in the torsion free lattice $W$. The resulting
relation is $N_\alpha u=0$, with the coefficient of $z_{ijk}$
in $u$ congruent to $\alpha(g_k)$ plus that multiplicity.
This is the claimed reduction.

For an edge $\{\alpha,\beta\}$ of distinct points of $P_1$
write $\lambda=\alpha+\beta$ and put
\begin{equation}\label{eq:edges}
 R_{\alpha\beta}=\sum_{g\in\ker\lambda}(-1)^{\alpha(g)}g,\qquad
 r_{\alpha\beta}=\rank\big[(a,b)\mapsto h(\lambda ab)\big]
                         _{K_\alpha\times K_\beta}.
\end{equation}
For $a\in K_\alpha$, $b\in K_\beta$ choose lifts $u,v$ as above
annihilated by $N_\alpha,N_\beta$, respectively. We claim
\begin{equation}\label{eq:edgepairing}
    B_A\big(R_{\alpha\beta}f(u),f(v)\big)=\tfrac12 h(\lambda ab).
\end{equation}
Indeed $2R_{\alpha\beta}=N_\alpha+N_\beta$. Both sums are
self-adjoint for the polarization of $Q_0$ by invariance and
$g^2=1$, so the real part of \eqref{eq:half} contributes zero.
Modulo two $R_{\alpha\beta}$ acts as $(g-1)(t-1)$ for a basis
$g,t$ of $\ker\lambda$. Modulo the cube of the augmentation ideal
this equals
\[
             \sum_{i=1}^3\lambda(g_i)(g_j-1)(g_k-1),
                \qquad\{j,k\}=\{1,2,3\}\setminus\{i\}.
\]
The coefficients are the complementary minors of size two of the
coordinate rows of $g,t$, giving precisely the nonzero covector
annihilating those rows. Equation~\eqref{eq:hgeneral} now gives
\eqref{eq:edgepairing}.

\subsection{Counting the labels}
Fix $g\ne1$ and $\eps\in F$ with
$\alpha(g)=\beta(g)=\eps$. Complete $g$ to a basis $g,t$ of
$\ker\lambda$, and set
\[
 M=(1+(-1)^\eps g)A,\qquad D=1+(-1)^{\alpha(t)}t,\qquad
 C=DM=R_{\alpha\beta}A .
\]
The matrix in \eqref{eq:edgepairing} shows that
$\dim_F C[2]\ge r_{\alpha\beta}$. In detail, choose lifts of
bases on the two sides. Pairing against the second list maps the
subgroup of $C$ generated by the first list of images onto a binary
space of dimension $r_{\alpha\beta}$. For any finite abelian
$2$-group $J$, the dimensions of $J/2J$ and $J[2]$ agree, and
$J[2]\subseteq C[2]$ for $J\le C$. Moreover $D^2=2D$ gives
$C[2]\subseteq\ker(D|_M)$. Thus
\begin{equation}\label{eq:edgeorder}
          |M|=|C|\,|\ker(D|_M)|\ge2^{2r_{\alpha\beta}} .
\end{equation}

By Lemma~\ref{lem:twoedges} in Appendix~\ref{sec:edgeapp}
there are two disjoint edges of rank at least three. Some $g\ne1$
separates them into the two planes $\alpha(g)=0$ and $\alpha(g)=1$.
Indeed the difference of the starting points lies outside the span
of the two edge directions, since otherwise the edges would meet
over $F$. Take a functional killing the directions and nonzero on
that difference. Applying \eqref{eq:edgeorder} to the two planes
and using $(1-g)(1+g)=0$ gives
\[
             |A|\ \ge\ |(1+g)A|\,|(1-g)A|\ \ge\ 2^6\,2^6 .
\]
This proves the lower bound of Theorem~\ref{thm:4096}. The example
of Proposition~\ref{prop:cube} gives equality.

\subsection{Equality with labels of order four}
We give a second equality case. Use $K,\tau,c_i,d_i$ from
Section~\ref{sec:involutions}, with $w=(1,t,t^2)$. Put
\[
 \begin{gathered}
 A=(\Z/4)^2\oplus F^2\oplus K^2,\qquad X=(a,b,p,q;y,v),\\
 R(X,X')=\frac{a b'}4+\frac{p q'+\tau(yv')}2 .
 \end{gathered}
\]
Take the zero associator and the displayed biadditive braiding.
The diagonal is nondegenerate, being a sum of hyperbolic pairs.
Write $x=\bar a w_1+\bar b w_2+p w_3$, where bars indicate
reduction modulo two. For $u\in K$ put $u_j=\tau(w_j u)$ and
$\iota(u)=(2u_2,2u_1,0,u_3;0,0)$. Then $2A\subseteq\iota(K)$.
Define
\[
 U_i(X)=c_i v+d_i y+c_i d_i x,\qquad
 (g_i-1)X=\iota(U_i(X))+(0,0,0,0;c_i x,d_i x).
\]
These differences are killed by two and their products give
$\iota((c_i d_j+c_jd_i)x)$. Hence the $g_i$ are commuting
involutions, independent by their action on $y,v$.

For a biadditive braiding on a finite abelian group we may again
compute the three connecting maps on an integral resolution.
In \eqref{eq:three} use $\T$-valued biadditive forms and their
diagonal image in the first sequence. In the second take
$T\mapsto T-T^{\mathsf t}$, which surjects onto the alternating
forms by taking the strict upper triangle in cyclic coordinates.
In the third take normalized functions with biadditive polarization
and map them to their polarizations. The kernel is $A^\vee$.
Every symmetric biadditive form is such a polarization since the
corresponding abelian extension by $\T$ splits. The proof of
Proposition~\ref{prop:connecting} now applies, with the signs
fixed by \eqref{eq:braid} and \eqref{eq:mono}. In this example the
changes of braiding and the tensorators have order dividing two.

In output labels take the bilinear phases
\[
 T_i(X,X')=\tfrac12\big(\tau(d_i x y')+(U_i(X))_2\,\bar b'\big).
\]
Since the $g_i$ are involutions, expanding the braiding gives
$R(g_iX,g_iX')-R(X,X')=T_i(X,X')+T_i(X',X)$, proving spin
invariance as well. In the periodic resolution the change of the
second term under $g_j$ is
$\tfrac12((c_i d_j+c_jd_i)x)_2\,\bar b'$, symmetric in $i,j$
and zero for $i=j$. Thus it contributes nothing to $d_GT$.
The mixed terms of $d_GT$ are
$\tau((c_i d_j+c_jd_i)xx')/2$ and the pure terms are
$\tau(c_i d_i xx')/2$. They depend only on the fixed quotient $x$.
Choose their quadratic refinements on this quotient, as in
Lemma~\ref{lem:short}. By \eqref{eq:twicer} the only possibly
nonzero entries of the defect are
\[
          O_{iij}(X)=O_{ijj}(X)
              =\tfrac12\tau((c_i d_j+c_jd_i)x^2)\qquad(i<j).
\]

To pair with this cocycle, choose a label at $ijk$ with
$x=w_iw_jw_k$ and $y=v=0$. In direction $i$ the boundary uses
$g_i-1$ or $1+g_i=(g_i-1)+2$ up to sign. Its component at each
$jk$ belongs to $\iota(K)$ because $2A\subseteq\iota(K)$ and
$\sum_i c_iw_i=\sum_i d_iw_i=0$. Changing $y$ at each triple by
$Y_{ijk}$ adds $\iota(\sum_i d_iY_{ijk})$ to that boundary.
The entries are symmetric in the indices. Set $Y_{ijk}=0$ on
triples without a $3$ and solve for $Y_{3jk}$ in increasing order
of the number of indices $3$ in $jk$. This kills the boundary
since $d_3=1$, without changing any $x$. The resulting cycle
pairs to $\tau(\Delta(w))/2=1/2$, since $c_i d_j+c_jd_i=w_k$
for distinct indices and $\Delta(w)$ is the product of all
nonzero elements of $K$. This completes the proof of
Theorem~\ref{thm:4096}.

% classification.tex
\section{The classification by rank and Gauss sum}\label{sec:classification}

By \eqref{eq:primary} we can take $A=A_2=F^m$. Write
$\theta(x)=\ii^{Q(x)}$, where $Q:A\to\Z/4$. Indeed,
$\theta(x)^4=\theta(2x)=1$. Write
\[
 Q(x+y)-Q(x)-Q(y)=2B(x,y),\qquad
 \phi(x)=B(x,x)=Q(x)\bmod2 .
\]
Here $B$ is a nonsingular symmetric bilinear form over $F$ and
$\phi$ is linear. Let $w$ be its characteristic vector, determined by
$B(x,w)=\phi(x)$. Every isometry fixes $w$.

\subsection{Real spins}
If $B$ is alternating, then $Q=2q$ and $m$ is even. In this case
$\xi_2=(-1)^{\Arf(q)}$. Corollary~\ref{cor:real} gives precisely
the cases where $\nu$ is finite. In dimension ten the nonzero
case has minimum $16$ by Proposition~\ref{prop:ten}
and Corollary~\ref{prop:order}. Indeed a group of order less than $16$ has
Sylow $2$-subgroups of order at most eight. In dimension twelve
both signs admit the group of order eight in
Proposition~\ref{prop:cube}. In every larger even dimension one can
extend that action trivially on a nonsingular complement of the
required type. No smaller group works by Corollary~\ref{prop:order}.
In particular the nonzero example of Proposition~\ref{prop:ten}
also becomes unobstructed on all its proper subgroups.

\subsection{Removing an odd spin exponent}
Suppose $B$ is nonalternating. Then $w\ne0$ and
$\phi(w)=m\bmod2$. To see the parity, split off nonsingular lines
until the remaining form is alternating. The characteristic vector
is the sum of the chosen unit vectors, and the remaining dimension
is even.

If $m$ is odd, the orthogonal splitting
$A=\langle w\rangle\perp w^\perp$ identifies $O(A,\theta)$ with the
orthogonal group of the binary form $q=Q|_{w^\perp}/2$. The line
is fixed pointwise, so the obstruction vanishes for a given action
exactly when it vanishes on $w^\perp$, by Lemma~\ref{lem:sum}.
Now
\[
        \xi_2=\frac{1+\ii^{Q(w)}}{\sqrt2}\,(-1)^{\Arf(q)} .
\]
The sign of the real part detects the sign of $q$, giving all odd
rows of the table.

For even $m$ we can change to a binary quadratic space of the
\emph{same} dimension with a specified fixed vector. Adjoin a line
$\langle z\rangle$ with $Q(z)=\eta\in\{1,-1\}$ on which the group
acts trivially. The enlarged space has characteristic vector $w+z$,
and its orthogonal complement is
\[
      E=\{x+\phi(x)z:x\in A\}.
\]
The two orthogonal decompositions
$A\perp\langle z\rangle=\langle w+z\rangle\perp E$ have a fixed
line each. Identifying $E$ with $A$ as a vector space gives the
binary quadratic form and polar form
\begin{equation}\label{eq:change}
 q_\eta(x)=\frac{Q(x)+\eta\widetilde\phi(x)}2,\qquad
 B'(x,y)=B(x,y)+\phi(x)\phi(y),
\end{equation}
where $\widetilde\phi$ takes the values $0,1$. The form $B'$ is
nonsingular alternating, and $B'(x,w)=\phi(x)$.

The image of the original isometry group is exactly
\begin{equation}\label{eq:stab}
                 O(A,\theta)=O(E,q_\eta)_w .
\end{equation}
Indeed, an isometry of $q_\eta$ fixing $w$ preserves $\phi$ and
therefore recovers $Q$ from \eqref{eq:change}. Conversely, every
isometry of $Q$ has the required properties. Two applications of
Lemma~\ref{lem:sum} show that for \emph{each} group action the
obstruction vanishes exactly when it does for the corresponding
action in \eqref{eq:stab}. This argument applies even when the
original category requires a nontrivial associator.

\subsection{The fixed vector and the two borderline dimensions}
A change of variables gives
\begin{equation}\label{eq:conj}
 \overline{\xi_2}=2^{-m/2}\sum_x(-1)^{\phi(x)}\ii^{Q(x)}
                    =\ii^{-Q(w)}\xi_2 .
\end{equation}
The Gauss sum has absolute value one after normalization, since
expanding the squared absolute value and summing the characters
$(-1)^{B(x,y)}$ leaves only $y=0$. Thus $\xi_2$ is real for
$Q(w)=0$ and purely imaginary for $Q(w)=2$.

Suppose first that $Q(w)=0$. Then $w$ is a nonzero singular
vector of $E$. For $\phi(x)=1$ the contributions of $x$ and
$x+w$ cancel in both the Gauss sum for $Q$ and that for $q_\eta$.
For $\phi(x)=0$ the summands agree, so
$\xi_2=(-1)^{\Arf(q_\eta)}$. The lower bounds for the full
orthogonal group also apply to its stabilizer. The actions realizing
the bounds in dimensions ten and twelve fix nonzero singular
vectors by Propositions~\ref{prop:ten} and~\ref{prop:cube}.
The same holds for their orthogonal extensions. By transitivity
on the nonzero singular vectors, one can conjugate these actions
into the stabilizer of $w$.

Now suppose that $Q(w)=2$. Then $q_\eta(w)=1$ and
$q_{-1}=q_1+B'(-,w)$. Translating the Gauss sum by $w$ shows
that $q_{-1}$ and $q_1$ have opposite signs. In dimensions at
most ten we can therefore take the plus form in
\eqref{eq:stab}, which gives vanishing. In dimension twelve an
obstructed group of order less than $16$ would have a subgroup
$C_2^3$ with nonzero class fixing the nonsingular vector $w$.
This contradicts the equality assertion of
Corollary~\ref{prop:order}.

To attain $16$ in this last case take a partner $y$ with
$B'(w,y)=1$. The plane spanned by $w,y$ has Arf invariant
$q_\eta(y)$. Adding a vector of value one in its perpendicular
space to $y$ changes this invariant. We can thus arrange for
the complement to have dimension ten and minus type. Apply
Proposition~\ref{prop:ten} on the complement and fix the plane.
In even dimension at least fourteen the complement has dimension
at least twelve. Either sign then admits an obstructed $C_2^3$
action. This completes the proof of Theorem~\ref{thm:table}.
For Theorem~\ref{thm:toric}, combine Proposition~\ref{prop:cube},
the plus case of Corollary~\ref{cor:real} and Theorem~\ref{thm:4096}.
An example at any multiple of $4096$ is obtained by adjoining an
orthogonal cyclic factor with trivial action as described in the
introduction.
\space
% inversion.tex
\section{Two actions on 512 labels}\label{sec:inversion}

We use four independent labels of order four. For $r=1,3$
let $M_r$ be as in
\eqref{eq:Mt}. In the case $r=3$ first pull the form back by the
automorphism
\[
 \psi(x,e)=(x_1,x_2,x_3,x_4+2e,\ x_4+e)
\]
of $(\Z/4)^4\oplus\Z/2$. It is invertible since its last two
coordinates determine the parity of $x_4$, then $e$, and then
$x_4$ modulo four. The two forms in the coordinates used below are
\[
 Q_1=q_1,\qquad Q_3(x,e)=q_3(\psi(x,e))=q_1(x,e)+\frac{x_4+e}{2}\pmod1 .
\]
Both have perfect polar pairing. In either case write $q_A=Q_r$,
$z=(0,1)$ and $w(x,e)=(-x,e)$. The relation $2q_A(z)=1/2$
will test whether a group containing inversion $w$ acts coherently.

\subsection{The square of inversion}
On $\Z^5$ put
\[
 b_0(X,Y)=\frac{\sum_{j=1}^3 X_jY_j+\alpha X_4Y_4+2\beta X_5Y_5}{8}
                     \pmod1 ,
\]
where $(\alpha,\beta)=(1,1)$ for $Q_1$ and $(5,-1)$ for $Q_3$.
Let $s:A\to\Z^5$ take least nonnegative representatives, and write
$k(x,y)=s(x)+s(y)-s(x+y)$ and $L_x=s(x)+s(-x)$. In this
subsection $x,y,u$ denote whole labels. Both $k$ and $L_x$
take values in $D=4\Z^4\oplus2\Z$.
We have $b_0(D,D)=0$ and $2b_0(D,\Z^5)=0$.
A skeletal model is given in additive phases by
\[
 R(x,y)=b_0(s(x),s(y)),\qquad
 \omega(x,y,u)=b_0(s(x),k(y,u)).
\]
Indeed the two-cocycle identity for $k$ and $b_0(D,D)=0$ give
the pentagon. The hexagons reduce to
$R(x,y+u)-R(x,y)-R(x,u)=-\omega(x,y,u)$
and its transpose, since $\omega$ is symmetric in the last two
entries and has order dividing two. The diagonal of $R$ is $q_A$.

Assume that a subgroup $G\le O(A,\theta)$ containing $w$ admits
a coherent lift. In the input convention of \eqref{eq:braid} we
may take the tensorator of inversion to have phase
\begin{equation}\label{eq:tw}
 t_w(x,y)=-b_0(s(x),L_y)=-R(x,y)-R(x,-y).
\end{equation}
For \eqref{eq:braid} substitute $s(-x)=-s(x)+L_x$.
For \eqref{eq:assoc} use
$L_y+L_u-L_{y+u}=k(y,u)+k(-y,-u)$. Both calculations use the
two vanishing properties of $b_0$ above. This choice is permissible
since any two lifts of the same permutation are isomorphic.

Write $\lambda=p_{w,w}$ and
$\gamma_g=p_{w,g}-p_{g,w}$, the comparison $F_wF_g\to F_gF_w$.
The identity $t_w(-x,-y)+t_w(x,y)=0$ makes $\lambda$ a character.
By monoidality at $x,-x$,
\[
\begin{split}
 \gamma_g(x)+\gamma_g(-x)
 &=t_w(gx,-gx)+t_g(x,-x)-t_g(-x,x)-t_w(x,-x)\\
 &=q_A(x)-q_A(gx)=0 .
\end{split}
\]
Here the second line uses \eqref{eq:braid} and \eqref{eq:tw}.
Moving $F_g$ past two copies of $F_w$ and comparing with first
contracting $F_w^2$ gives
\begin{equation}\label{eq:invariant}
       \lambda(gx)=\lambda(x)+\gamma_g(x)+\gamma_g(-x)=\lambda(x).
\end{equation}
In particular $\lambda$ kills $\sum_{g\in G}(g-1)A$.

On $T=A[2]$ the phase in \eqref{eq:tw} is $-ef/2$ for labels
with last coordinates $e,f$. This coordinate is preserved by every
isometry on $T$, since it is detected by $2q_A$. The tensorators
of $F_w F_g$ and $F_g F_w$ thus agree on $T$. Hence
$\gamma_g|_T$ is additive. From \eqref{eq:assocG} and centrality
of $w$ we obtain
\begin{equation}\label{eq:gam}
 \gamma_{gh}(y)=\gamma_g(hy)+\gamma_h(y),\qquad
                   \gamma_w(y)=0\qquad(y\in T).
\end{equation}
In the first identity the two extra terms $p_{g,h}(wy)$ and
$p_{g,h}(y)$ cancel because $wy=y$.

\subsection{Two generators in each case}
Put $p=(1,1,1,1)^{\mathsf t}$ and $\sigma=p^{\mathsf t}x$. Define
\[
 C_p(x,e)=\big(x+(\sigma+2e)p,\ e+\sigma\big),\quad
 P=(12),\quad S=\operatorname{diag}(-1,1,-1,1),\quad
 t=SPC_p,\quad d=t^2 ,
\]
where $P,S$ fix the last summand. The value of $\sigma$ is
unchanged modulo four by $C_p$, so $C_p$ is an involution.
The change in $Q_1$ is
\[
 \frac{2\sigma(\sigma+2e)+4(\sigma+2e)^2}{8}
       +\frac{(e+\sigma)^2-e^2}{4}
         =\sigma^2+3\sigma e+2e^2\equiv0\pmod1 .
\]
Also $C_p$, $S$ and $P$ preserve $x_4+e\bmod2$, so $t$ preserves
both forms.

For each $r$ define $a,b$ to fix the last coordinate $e$ and to
act on the first four coordinates as follows:
\begin{equation}\label{eq:tgens}
\begin{array}{c|cc}
 r & a x & b x\\ \hline
 1 &(x_2,x_1,x_4,x_3)&(x_3,x_4,x_1,x_2)\\
 3 &(-x_2,-x_1,2x_3+x_4,x_3+2x_4)&
       (x_3,2x_2+x_4,-x_1,x_2+2x_4).
\end{array}
\end{equation}
In the second row the pair $(u,v)$ with $v=x_4$ and $u=x_3$ or
$x_2$ is sent to $(2u+v,u+2v)$. This changes $Q_1$ by
$(u+v)^2/2$, canceled modulo one by the change $(u+v)/2$ of the
extra term in $Q_3$. Thus these maps preserve the indicated forms.

We claim that $G_r=\langle b,t\rangle$ has order $32$ or $64$
according as $r=1$ or $3$. Write $[g,h]=ghg^{-1}h^{-1}$.
The relations used in both cases are
\begin{equation}\label{eq:conjgroup}
  a^2=d^2=1,\qquad tat^{-1}=wa,\qquad
  tbt^{-1}=wab,\qquad dbd^{-1}=wb .
\end{equation}
In addition, $(b^2,[a,b])=(1,1)$ for $r=1$ and $(S,d)$ for
$r=3$. Here are matrices to check the relations directly.
Write $t(x,e)=(T_0x+2ep,e+\sigma)$ and $d(x,e)=(D_0x,e)$. Modulo
four these matrices are
\[
 T_0=\begin{pmatrix}-1&2&-1&-1\\2&1&1&1\\-1&-1&2&-1\\1&1&1&2\end{pmatrix},
 \qquad D_0=T_0^2+2pp^{\mathsf t}=
 \begin{pmatrix}-1&2&2&0\\2&-1&0&2\\2&0&1&2\\0&2&2&1\end{pmatrix}.
\]
Indeed $T_0a=-aT_0$, $T_0b=-abT_0$, and $ab=D_0ba$ in the second row.
The reductions of $a,b$ are permutations, so the last coordinates
and the coefficients of $2e$ agree in these identities.
Also $D_0\equiv I\bmod2$ gives $d^2=1$.

We have $w,a\in G_r$ by \eqref{eq:conjgroup}.
The subgroup $K=\langle w,d,b^2\rangle$ is elementary abelian
of order four or eight, respectively. The two diagonal signs $w,S$
are independent, and $D_0$ commutes with both and has nonzero
off-diagonal entries. The subgroup is normal by
\eqref{eq:conjgroup} and $tb^2t^{-1}=(ab)^2=[a,b]b^2$.
Modulo $K$, the images of $a,b$ generate a normal group of order
at most four, and $t^2=1$. Conversely, on $A/A[2]$ the images
of $a,b$ are independent double transpositions, while $t$ acts
by $P(I+pp^{\mathsf t})$, outside this permutation group.
As $K$ acts trivially on that quotient, $[G_r:K]=8$, as claimed.
In the original coordinates of $M_3$ the action is that of
$\psi G_3\psi^{-1}$.

\subsection{Two evaluations at the same label}
Now let $G=G_r$. In the coinvariants under $a,b,w$ the four coordinate unit vectors
in the first summand of $A$ have the same image of order at most
two. The first four coordinates of $t(e_1,0)-(e_1,0)$ have even
sum, and its last coordinate is $1$. Thus $z$ lies in
$\sum_{g\in G}(g-1)A$, and \eqref{eq:invariant} gives
\begin{equation}\label{eq:zero}
                              \lambda(z)=0 .
\end{equation}

We next determine $\gamma_d(z)$. Since $ta=wat$ and $a^2=1$,
\eqref{eq:gam} gives for $y\in T$
\[
 \gamma_t((1+a)y)=\gamma_a((1+t)y),\qquad
 \gamma_a((1+a)y)=0 .
\]
Use $y=2(e_1+e_3)$ with last coordinate zero. Then
$(1+a)y=2p$ and $(1+t)y=2(e_1+e_2)=(1+a)2e_1$.
Since $tz=z+(2p,0)$, we conclude that
\begin{equation}\label{eq:gd}
           \gamma_d(z)=\gamma_t((1+t)z)=\gamma_t(2p,0)=0 .
\end{equation}

The subgroup $J=\langle b,d\rangle$ fixes $z$ and has
$[b,d]=w$. For $g,h\in J$ let
$\mu(g,h)=p_{g,h}(z)$ and $u(g)=t_g(z,z)$. Equations
\eqref{eq:assocG} and \eqref{eq:mono} show that $\mu$ is a
normalized two-cocycle with trivial coefficients and
\[
                2\mu(g,h)=u(g)+u(h)-u(gh).
\]
Consequently
\[
 \widetilde J=\{(g,v)\in J\times\T:2v=-u(g)\},\qquad
 (g,v)(h,v')=(gh,v+v'+\mu(g,h))
\]
is a central extension by $\{0,1/2\}$. Let $B,D$ lift $b,d$ and
put $W=[B,D]=(w,s)$. The commutator of $W$ and $D$ has phase
$\mu(w,d)-\mu(d,w)=\gamma_d(z)=0$ by \eqref{eq:gd}.
On the other hand $D^2$ is central, which implies
$DWD^{-1}=W^{-1}$. Thus $W^2=1$. Its phase is
\[
 2s+\mu(w,w)=-u(w)+\lambda(z)
             =2q_A(z)+\lambda(z)=\tfrac12
\]
by \eqref{eq:tw} and \eqref{eq:zero}, a contradiction.
This proves Theorem~\ref{thm:512}.

% finite.tex
\section{The minimum over all abelian anyon theories}\label{sec:finite}

We prove Theorem~\ref{thm:minimum}. The reduction
\eqref{eq:primary} has an important consequence for the lower bound.
If an obstructed theory had fewer than $512$ labels, its $2$-primary
part would have at most $256$ labels and would already carry the
obstruction. We will compute on all metric $2$-groups up to order
$512$, keeping the last order to identify the cases of equality.

\subsection{The finite result and its verification}\label{subsec:counts}
The following are counts of presentations and isometry classes.
The trivial group, whose obstruction vanishes, is omitted.
The last row counts classes for which the full isometry group
has nonzero obstruction.
\begin{equation}\label{eq:counts}
\begin{array}{lrrrrrrrrr}
\toprule
 |A|&2&4&8&16&32&64&128&256&512\\ \midrule
 \text{Presentations}&2&9&16&51&94&225&412&872&1568\\
 \text{Isometry classes}&2&9&12&30&48&99&150&281&416\\
 \text{Nonzero}&0&0&0&0&0&0&0&0&4\\
\bottomrule
\end{array}
\end{equation}
The four classes counted in the last column are those in
\eqref{eq:Mt}. In all four
cases the isometry group has order $6144$ and a Sylow $2$-subgroup
has order $2048$.

The file \texttt{metric\_groups\_512.json} contains the
certificates. From the directory containing the supplementary
programs, the command
\begin{center}
 \texttt{python -I -B verify\_metric\_groups\_512.py -{}-both}
\end{center}
checks the comparison equations in two models. The default uses
the lattice model below. The option \texttt{-{}-build} regenerates
the data from the block lists, without reading a previous certificate.
We describe the proof of coverage, the system of congruences, and
the tests on the supplied solutions and contradictions. The program
uses only integer arithmetic.

\subsection{Presentations of the metric groups}
Put the cyclic orders $d_i$ in decreasing order, allowing repetitions.
At each distinct order $d=2^a$ of multiplicity $r$ we use one of
the following lists of orthogonal summands, with values in $\T$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item Take $r$ lines $t x^2/(2d)$ with the coefficients $t$ in
nondecreasing order, odd and in $[1,\min(8,2d))$.
\item For even $r$, take $r/2$ planes $xy/d$, with the option
to replace the last by $(x^2+xy+y^2)/d$.
\end{enumerate}
The formal sum of the logarithms $\log_2 d$ over the cyclic
coordinates is fixed to give the required group order.

Here are details of the reduction, including the convention that
the two lists at a fixed order are alternatives. See also
\cite[Definition~3.11 and Theorem~3.19]{Zhu}. Let $d$ be the
exponent of the group still to be decomposed. Write the values of
the pairing with denominator $d$ and take the numerators modulo $d$.
An odd diagonal numerator splits off a nonsingular cyclic summand
of order $d$. If all diagonal numerators are even, perfection
gives a pair with odd mutual numerator. Its pairing matrix has unit
determinant over $\Z/d$ and splits off a nonsingular free plane.
In either case projection to the summand uses the inverse pairing
matrix. Continue on its orthogonal complement.

Group the resulting summands by order. If a line of odd numerator
occurs at order $d$, the reduced pairing matrix on that block is
nonalternating and has an orthonormal basis. Indeed split off unit
lines, then use one unit line to replace a remaining alternating
plane by two more lines. For a unit vector $u$ orthogonal to a
symplectic pair $v,w$, the vectors $u+v,u+w,u+v+w$ are orthonormal.
Lift the resulting basis and orthogonalize successively using the
unit diagonal pivots over $\Z/d$. This gives case (i) because
twice the quadratic value is the diagonal pairing. Changing a
generator multiplies $t$ by an odd square. Every residue $1\bmod8$
is a square modulo every higher power of two, by lifting an odd
root one bit at a time. This gives the indicated coefficient list.

In the remaining case the form has denominator $d$ throughout the
block. Reduce its numerator modulo two and use the two Arf types
of Section~\ref{subsec:binary}. The binary change of basis lifts
one step at a time. If the error modulo $2^{j+1}$ is $2^j k(x)$,
where $k$ is binary quadratic, changing coordinates by $1+2^j D$
for $j\ge1$ adds $2^j B(x,Dx)$ modulo $2^{j+1}$. As in the proof
of Corollary~\ref{cor:projective}, $D$ can be chosen to cancel the
error. This proves case (ii).

For each presentation the verifier computes the orders of its cyclic
factors and the joint distribution of element order and quadratic
value. Distinct retained representatives have distinct such data.
Every discarded presentation has a supplied isometry to a retained
one, checked on the orders and quadratic values of the images of
the generators and on every mutual pairing. This suffices because
the resulting homomorphism preserves the perfect pairing and the
groups have the same size. Each presentation is marked off exactly
once. No uniqueness theorem for the block lists is required.

\subsection{Passing to a Sylow subgroup}
For a retained form let $O=O(A,\theta)$. Its order is computed
by a stabilizer chain. For a basis element, try every image of the
prescribed order and quadratic value compatible with the images
already fixed. Extend each candidate by the same search on the
remaining basis elements, stopping at one completion if there is
one. The number of candidates admitting a completion is the orbit
length. Fix that element and continue. The product of orbit
lengths gives the group order, and one completion per image at
each step gives generators.

For each cyclic order $d$ use the characteristic binary quotient
\[
        A[d]\big/\big(A[d/2]+2A[2d]\big).
\]
Here $A[k]$ is the kernel of multiplication by $k$. In the given
coordinates the action on this quotient is just the corresponding
diagonal block modulo two. Construct a full flag in it by taking
at each step an orbit of odd size on the nonzero vectors modulo
the current subspace. Such an orbit exists because the set has odd
cardinality. Pass to the stabilizer of one vector in that orbit,
keeping earlier flag conditions. Its index is odd, and the
stabilizer chain above works with the extra linear restrictions on
the images, using a basis adapted to the flags.

On $A/2A$ the final group acts by block lower triangular matrices
with upper unitriangular diagonal blocks, since maps from shorter
cyclic factors to longer ones have even entries in the latter.
Reversing the order of the blocks makes the matrices upper
unitriangular. The kernel of the action on $A/2A$ is
a $2$-group, as follows by filtering maps $1+f$ by
$f(A)\subseteq 2^jA$ for $j\ge1$. Thus we have obtained a Sylow
$2$-subgroup $P$. The verifier also checks that its order is the
largest power of two dividing $|O|$. Restriction to $P$ is injective
on $H^3(O,A^\vee)$ by transfer, because the index is odd.

\subsection{Normal words and comparison maps}\label{subsec:normal}
Use generators $s_1,\ldots,s_l$ of $P$ for which the strictly
increasing words give unique representatives, including the empty
word. The rules have the form
\begin{equation}\label{eq:collect}
     s_j s_i\ \longrightarrow\
 \begin{cases}
   s_i\,v & j>i,\\
   v      & j=i,
 \end{cases}
 \qquad
 v\text{ strictly increasing with indices greater than }i .
\end{equation}
We explain the checks on this choice. Order the binary digits of
the basis adapted to the flags first by increasing order of the
element $2^k e_i$ they represent, then by decreasing $d_i$, then
by flag order. The initial segments generate a series with successive
quotients of order two. Each generator fixes each digit modulo
earlier digits. Record its first changed digit $i$ and the last
nonzero digit $j<i$ of the difference, ordering these records by
$(i,-j)$. Generators with the same record can be divided to raise
the record. The program uses this elimination to choose generators
with distinct increasing records. In a product of strictly increasing
indices, the first nonidentity factor determines the record of the
product, since the other factors change its first affected digit
only by lower digits. Canceling a common prefix proves distinctness
of the words. The verifier checks the flag condition, the isometries,
the rules on the actual group elements and $2^l=|P|$. Thus the
resulting normal words cover the full group.

Here is why the rules terminate even when a replacement increases
length. Induct on the alphabet size. The number of occurrences of
the smallest letter never increases. Once it is constant, divide
the word into blocks separated by this letter. Within each block
the maximum number of further reductions using larger letters is
finite by induction and finite branching. Order the blocks from
left to right, comparing for each block first that maximum and then
its length. A reduction within a block lowers its maximum. A move
past the smallest letter shortens the block to its left by removing
the last letter, which cannot increase the maximum. This gives a
strict lexicographic decrease. Termination and distinctness therefore
make \eqref{eq:collect} a presentation.

Fix a braided tensor functor for each generator. For each rule
choose a monoidal natural isomorphism from its left word to its
right word. The entire group admits a coherent lift if and only if
these choices can be made so that for every $k\ge j\ge i$ the
two reductions of $s_k s_j s_i$ give the same isomorphism.
For this check start at the left or at the right pair and then
always reduce the leftmost available pair.

Indeed, a coherent action gives comparisons for arbitrary words by
composition, independently of parenthesization. Transporting each
generator to its chosen representative supplies the rule maps.
Conversely disjoint reductions commute by naturality and the listed
overlaps give all other ambiguities. The induction used in
Lemma~\ref{lem:lifting} now gives a unique comparison to normal
form and hence an action. The difference of two parallel comparisons
is a character, so it suffices to test each overlap on the cyclic
generators of $A$.

\subsection{The equations in a strict model}\label{subsec:strict}
Write $L=\Z^r$, $D=\bigoplus_i d_i\Z e_i$ and $A=L/D$.
Let $b:L\times L\to\T$ be bilinear with the given quadratic form
on the diagonal. On a line use $t/(2d)$, and on a plane use the
upper triangular matrix with off-diagonal entry $1/d$ and diagonal
entries both $0$ or both $1/d$. Thus
\[
 b(D,D)=0,\qquad b(x,u)+b(u,x)=0\quad(x\in L,\ u\in D).
\]
Take objects $x\in L$ with phase arrows $(x,u,p)$ from $x$ to
$x+u$ for $u\in D$, composed by addition of phases. Define
\[
 (x,u,p)\otimes(y,v,p')=(x+y,u+v,p+p'-b(x,v)),
\]
with braiding of phase $b(x,y)$ and strict associativity.
Functoriality of tensor product uses $b(D,D)=0$. Braiding
naturality is
\[
            -b(x,v)+b(x+u,y+v)=b(x,y)-b(y,u),
\]
and the hexagons are bilinearity. Passing to complex morphism lines
and finite direct sums gives the pointed category on $A$ with the
specified spin.

Lift each isometry generator to an integer matrix $M$ by lifting
the entries of its columns to least nonnegative residues. We have
$MD\subset D$. The form $b(Mx,My)-b(x,y)$ is alternating on $L$.
Take its strict upper triangle $T_M$, so that
$T_M-T_M^{\mathsf t}=b(M\,\cdot,M\,\cdot)-b$. The verifier checks
for every generator the additional condition
\begin{equation}\label{eq:prefix}
                  T_M(D,L)=0 .
\end{equation}
This check uses the chosen block presentations and their order.
The functor takes $x$ to $Mx$, preserves the phase of each arrow,
and has tensorator $T_M(x,y)$. Indeed the change of this tensorator
on replacing $(x,y)$ by $(x+u,y+v)$ is
$T_M(x,v)=b(Mx,Mv)-b(x,v)$ by \eqref{eq:prefix}. This is precisely
naturality on arrows. The skew part verifies braiding compatibility.

For a word use the product matrix and the composed tensorator
\[
 T_{UV}(x,y)=T_U(Vx,Vy)+T_V(x,y).
\]
Here $U,V$ denote words as well as their matrices. For a relation
$U\to V$ put $\delta=V-U$, with $\delta L\subset D$. A component
of a comparison is an arrow from $Ux$ to $Vx$ of phase $p(x)$.
Naturality makes $p$ periodic modulo $D$. Monoidality is exactly
\begin{equation}\label{eq:RUV}
   \partial p(x,y)=R_{UV}(x,y)
       :=T_V(x,y)-T_U(x,y)-b(Ux,\delta y).
\end{equation}
This follows by tensoring the components at $x,y$ and using the
arrow rule. The right side is symmetric, since its skew part reduces
to $b(\delta x,Uy)+b(Uy,\delta x)=0$. It vanishes on $D\times L$
by \eqref{eq:prefix} and $b(D,D)=0$.

Put $K=\exp A$ and $d=2K$. Write $R_{UV}$ as a symmetric integer
matrix $S$ divided by $d$ modulo one. A particular solution is
\begin{equation}\label{eq:phase}
         p^0_{UV}(x)=
      \frac{x^{\mathsf t}Sx-\sum_i d_i S_{ii}x_i}{2d}\pmod1 .
\end{equation}
Its polarization is \eqref{eq:RUV}, and it vanishes at $d_i e_i$.
Since the polarization is zero with arguments in $D$, it descends
to $A$. Every solution has the form
\[
      p_{UV}(x)=p^0_{UV}(x)+\sum_i a_{UV,i} x_i/d_i,\qquad
                            a_{UV,i}\in\Z/K .
\]
Using coefficients modulo $K$ merely repeats characters when
$d_i<K$.

For a step inside a word, evaluate the comparison on the suffix
applied to the input. The prefix leaves the phase unchanged by
\eqref{eq:prefix} and the chosen functor on arrows.
Subtracting the two path sums at each basis element gives one
equation modulo $K$, since the constant difference is a character
value in $\tfrac1K\Z/\Z$. During this computation the matrices of
words may be reduced modulo $2d$, as seen from
\eqref{eq:RUV}--\eqref{eq:phase}. The system has
$r\binom{l+1}{2}$ unknowns and $r\binom{l+2}{3}$ rows.

The data for each system $Ma=b'$ consist either of a vector $a$
satisfying every row or of coefficients $c$ such that
\[
             c^{\mathsf t}M=0,\qquad c^{\mathsf t}b'\ne0
                              \quad\text{in }\Z/K .
\]
The verifier regenerates the rows and checks these equalities
directly. To find certificates one can eliminate odd pivots, divide
the remaining even equations and the modulus by two, and continue,
tracking row combinations. The verification requires no choice of
pivots. This proves \eqref{eq:counts} with the supplied data.

\subsection{A check on a skeleton}
For a second construction of the equations take the section $s$ of
least nonnegative representatives, with $k(x,y)=s(x)+s(y)-s(x+y)$.
Using arrows of phase zero to identify objects with their chosen
representatives gives
\[
 R(x,y)=b(s(x),s(y)),\qquad
 \omega(x,y,z)=b(s(x),k(y,z)).
\]
If $g$ is induced by $M$, its input tensorator becomes
\[
 t_g(x,y)=T_M(s(x),s(y))
        -b\big(s(gx),M s(y)-s(gy)\big).
\]
The second term comes from the tensor product of the two arrows
$s(gx)\to Ms(x)$ and $s(gy)\to Ms(y)$. Only diagonal entries of
$b$ contribute to this term on the listed blocks.
For a rule $U\to V$, compute $f=t_U-t_V$ by composition on the
finite labels. It is a symmetric two-cocycle by
\eqref{eq:braid}--\eqref{eq:assoc}. Solve $\partial p=-f$ by
taking
\[
 d_i p(e_i)=\sum_{k=0}^{d_i-1}f(ke_i,e_i),\qquad
 p(x+e_i)=p(x)+p(e_i)-f(x,e_i).
\]
The first formula ensures periodicity along a generator. The
cocycle equation and symmetry ensure independence of the order
of addition. This is the splitting of the abelian extension
defined by $f$ after choosing lifts of the cyclic generators of the
required orders. The program uses representatives of the phases with
denominator $d$ before division by $d_i$, then a common denominator
$Kd$. The freedom in the solutions again consists of all characters.
This procedure, checked by the option \texttt{-{}-both}, uses a
separate set of solution and contradiction certificates.

\subsection{Minimum orders in the four exceptional cases}
Reversing every phase sends a coherent lift to one for the
opposite quadratic function and preserves $\nu$. There are
isometries from $-q_1$ to $q_7$ and from $-q_3$ to $q_5$.
For an explicit check encode $(x_1,x_2,x_3,x_4,e)$ as
$x_1+4x_2+16x_3+64x_4+256e$. The images of the five generators,
in order, are
\[
 (64,262,280,289,298),\qquad (262,280,289,64,298),
\]
respectively. Substitution on generators and their pairwise sums
verifies both maps.

It remains to test $M_1,M_3$. Every finite action with nonzero
obstruction gives an image group with nonzero obstruction.
Restriction to a Sylow $2$-subgroup of that image is injective
on the obstruction group, and up to conjugation this subgroup
lies in our fixed $P$. Starting at $P$, for every nonzero result
we test all maximal subgroups up to $P$-conjugacy. When the result
is zero, all restrictions vanish, so this branch needs no further
tests. Every proper subgroup of a finite $2$-group lies in a maximal
one, and all maximal subgroups have index two. Thus this search
finds every possible minimum.

The elements of $P$ are indexed by the bit patterns of the normal
words in Section~\ref{subsec:normal}. In a subgroup take one
element for each possible first nonzero bit and order the selected
elements by that bit. The verifier checks directly that their
increasing words are distinct and cover the subgroup and that the
collected pair products satisfy \eqref{eq:collect}. The kernels of
all nonzero characters to $F$ give the required maximal subgroups.
One finds the characters by running through the binary assignments
on the generators that satisfy all the rules. Taking the orbit of
each subgroup under conjugation by the generators of $P$ gives its
conjugacy class, represented by the least bit mask in that orbit.
The verifier reconstructs these orbits and checks that each
requested subgroup has exactly one record.

The pairs below give the number of representatives tested and the
number with nonzero class. The counts include only branches reached
by this procedure.
\begin{equation}\label{eq:minorders}
\begin{array}{c|rrrrrrrr}
\toprule
 |J| &2048&1024&512&256&128&64&32&16\\ \midrule
 M_1\ \text{tested}  &1&15&54&139&286&378&123&14\\
 M_1\ \text{nonzero} &1&12&33&69&102&37&8&0\\
 M_3\ \text{tested}  &1&15&54&139&284&352&51&0\\
 M_3\ \text{nonzero} &1&12&33&67&88&14&0&0\\
\bottomrule
\end{array}
\end{equation}
It follows that $\nu(M_1)=32$ and $\nu(M_3)=64$.
The two actions of Section~\ref{sec:inversion} therefore attain
the respective minima, and each restricts to zero on every proper
subgroup.

There are $262$ nonzero subgroup representatives for $M_1$ and
$215$ for $M_3$ in \eqref{eq:minorders}. For each of them the
verifier finds two generators $a,b$ with $ab\ne ba$, by comparing
their products on the cyclic generators of $A$. Every subgroup
omitted below a zero result has zero obstruction. Thus no abelian
subgroup can have a nonzero class in these cases, or in their
phase reversals. A group with abelian Sylow $2$-subgroups would
give such a subgroup by restriction and passage to the image.
This proves the last assertion of Theorem~\ref{thm:minimum}.

Finally, if $512\nmid N$ then the $2$-primary part of a group of
order $N$ has order at most $256$, so \eqref{eq:primary} and
\eqref{eq:counts} give vanishing. If $N=512k$, take the orthogonal
sum of $M_1$ and the cyclic group of order $k$ with quadratic
function $x^2/(2k)$ for even $k$ and $x^2/k$ for odd $k$. These
functions are well defined and have perfect polar pairing. The
action on $M_1$ extended trivially to the new summand retains its
nonzero class by Lemma~\ref{lem:sum}. This completes the proof of
Theorem~\ref{thm:minimum}.

% minimal-groups.tex
\section{Minimal symmetry groups of unbounded order}\label{sec:infinite}

Say that a finite group admits an obstruction if some action on
some finite metric group has $O_3\ne0$. We prove the last assertion
of Theorem~\ref{thm:symmetry}. In fact, for a finite abelian group
$K$ and even $n$ we have the following criterion for the semidirect
product in which a generator acts by inversion.

\begin{theorem}\label{thm:invertfamily}
The group $K\rtimes_{-1} C_n$ admits an obstruction exactly when
\[
      \dim_F K[2]\ge2
       \quad\text{or}\quad
      \big(4\mid\exp K\ \text{ and }\ 4\mid n\big).
\]
If $n$ is a power of two at least four, the group
$C_4\rtimes_{-1} C_n$ admits an obstruction and none of its proper
subgroups does. A faithful example uses $2n$ copies of the toric code.
\end{theorem}

\subsection{A formula for the pairing}
First let $K=\langle x\rangle=C_m$ and let $y$ generate $C_n$.
Put $X=x-1$, $Y=y-1$, $u=x^{-1}y$. Write $N_x=\sum_{i=0}^{m-1}x^i$ and $N_{-u}=\sum_{j=0}^{n-1}(-u)^j$.

\begin{lemma}\label{lem:inversecycle}
In the resolution below a three-chain with coefficients in $A$
is a quadruple $(a,b,c,d)$. The cycle conditions are
\begin{equation}\label{eq:metacycle}
 Xa=(1+y)b,\qquad N_x b=N_{-u}c=s,\qquad Xc=-Yd.
\end{equation}
For a cycle one has $\langle O_3,(a,b,c,d)\rangle=B_A(d,s)$.
\end{lemma}
\begin{proof}
Use a free right integral resolution with one generator $e_{ij}$ in every
bidegree $(i,j)$ in the first quadrant. The horizontal coefficient
$D_i$ is $X$ for odd $i$ and $N_x$ for positive even $i$.
Extend $(T_0,T_1,T_2,T_3)=(y,-u,-y,u)$ with period four.
The vertical coefficient is $(-1)^i(T_i-1)$ for odd $j$ and
$(-1)^i\sum_{k=0}^{n-1}T_i^k$ for positive even $j$.
Thus $d(e_{ij})=e_{i-1,j}D_i+e_{i,j-1}V_{ij}$, where $V_{ij}$
is the vertical coefficient and terms outside the quadrant are
omitted. Since $D_iT_i=T_{i-1}D_i$ and $u^2=y^2$, these differentials
anticommute and square to zero. Horizontal homology leaves only
the column at $i=0$, where the vertical complex is the periodic
resolution for $C_n$. Thus we have a resolution. Order the
components by decreasing $i$ to obtain \eqref{eq:metacycle}.
In particular $xs=s$ and $ys=-s$.

As in Section~\ref{sec:groups}, perform the calculation on the
universal cycle in $W$ and pull the quadratic function back to
$W$. Lift this pullback to a real quadratic form $Q$ invariant
under $y$. This is possible since $H^1(\langle y\rangle,\Sym^2 L)=0$
by the cyclic case and independence of resolution following
\eqref{eq:dimtest}. For a free module
write $\Gamma^2$ for the submodule of the tensor square fixed by
interchange, $\gamma(v)=v\otimes v$ and
$v\odot w=v\otimes w+w\otimes v$. On $M=W/2W$, the two dual
sequences of \eqref{eq:binarysequence} are
\[
 \begin{gathered}
 0\longrightarrow\Lambda^2 M\longrightarrow\Gamma^2 M
                               \longrightarrow M\longrightarrow0,\\
 0\longrightarrow\Gamma^2 M\longrightarrow M\otimes M
                               \longrightarrow\Lambda^2 M\longrightarrow0 .
 \end{gathered}
\]
The first injection sends $v\wedge w$ to $v\odot w$, and the
first quotient sends $\gamma(v)$ to $v$. Apply the two homology
connecting maps in this order to the reduced three-cycle, and
lift the resulting one-cycle to a chain $U$ over $\Gamma^2W$.
By \eqref{eq:universal}, moving the two connecting maps to the
homology side gives the pairing as
\begin{equation}\label{eq:metadual}
        \tfrac12\langle d_GQ,U\rangle\pmod1 .
\end{equation}
This follows by adjunction of boundary and coboundary at each
step, using $(\Sym^2 L)^*=\Gamma^2W$. Changing the lift does
not affect the result because $d_GQ$ is integral. Any overall sign
has no effect by Proposition~\ref{prop:universal}. Only the first
component of $U$ is needed. Indeed, in our right resolution the
two entries of $d_GQ$ evaluate at $v$ as $Q(xv)-Q(v)$ and
$Q(yv)-Q(v)$, and the latter vanishes.

For this computation work modulo two, write $p=Xa=Yb$, and put
$S_z(v,w)=\sum_{0\le i<j<|z|}z^iv\otimes z^jw$, with $|z|$
the order of $z$. Lift the four entries of the cycle by $\gamma$
and take the boundary. In positions $(2,0),(1,1)$ the entries,
read in $\Lambda^2 M$, lift to
\[
     A_0=(a+b)\otimes p,\qquad
     B_0=S_x(b,b)+S_u(c,c)
\]
in $M\otimes M$. The first follows by expanding
$X\gamma(a)+Y\gamma(b)$. In the second the diagonal terms
$\gamma(N_x b)$ and $\gamma(N_u c)$ cancel, leaving the indicated
cross terms. Thus the first component we need is
\[
                 U_x=N_x A_0+(1+u)B_0\pmod2 ,
\]
where the group acts diagonally on tensor products.

Since $ux^i=x^{-i-1}y$, we have
$u S_x(b,b)=S_x(b+p,b+p)^{\mathsf t}$, with the transpose
interchanging tensor factors. Also $(1+u)S_u(c,c)=c\odot s$
by shifting the cyclic order one step. Telescoping $p=xa+a$
in the first or the second slot gives
\[
 \begin{aligned}
 S_x(p,b)&=N_x(a\otimes b)+a\otimes s,\\
 S_x(b,p)&=N_x(b\otimes xa)+s\otimes a,\\
 S_x(p,p)&=N_x(a\otimes p).
 \end{aligned}
\]
For example $\sum_{i<j}x^ip=x^ja+a$ for fixed $j$, and
$N_xp=0$. Using $S_x(b,b)+S_x(b,b)^{\mathsf t}
=\gamma(s)+N_x\gamma(b)$ now yields
\[
 U_x=\gamma(s)+(a+c)\odot s+
          N_x\big(\gamma(b)+a\odot p+xa\odot b\big)\pmod2 .
\]
The norm term pairs to zero against the $x$ component of
$d_GQ$, as does $\gamma(s)$ since $xs=s$. Lift the remaining
term integrally and use \eqref{eq:metadual}. With $B_Q$ denoting
real polarization, the pairing becomes
\[
 \tfrac12 B_Q(X(a+c),s)
  =\tfrac12 B_Q\big((1+y)b+(1-y)d,s\big)=B_Q(d,s)\pmod1 .
\]
The last equality uses $ys=-s$ on the integral lattice and
invariance of $Q$ under $y$. Reduction modulo one and the map
$W\to A$ give the asserted formula.
\end{proof}

\subsection{A faithful action on hyperbolic planes}
Take $m=4$ and $4\mid n$, and set $h=n/2$. On $F^n$ with cyclic
coordinates indexed by $j\in\Z/n$ take the binary form
\[
                    Q_U(z)=\sum_j z_j z_{j+h+1}.
\]
The radical of its polarization consists of vectors constant on
each parity class, since its equations are
$z_{j+h-1}=z_{j+h+1}$. The form vanishes on this radical.
In the quotient $U$ the even and odd coordinates span complementary
totally singular spaces of dimension $h-1$. Write $v_j$ for the
images of the basis vectors. Both the even and the odd sums of
the $v_j$ are zero.

Take four copies $U_i$ of $U$ and four hyperbolic planes with
bases $b_i,d_i$, for $i\in\Z/4$. Their orthogonal sum $A$ is
hyperbolic of dimension $4n$. Write $v_{i,j}$ for the vectors in
$U_i$, $B$ for the binary polarization, and take the additive spin
to be half the binary form, so $B_A=B/2$. Let $x$ shift $i$ by
one on every summand. Let $S$ negate $i$ and shift $j$ by one
where present. Then $SxS^{-1}=x^{-1}$. Put
$p_i=v_{i,0}+v_{i+1,0}$ and define
\[
 Tb_i=b_i,\qquad Td_i=d_i+p_i,\qquad
 Tw=w+\sum_i B(w,p_i)b_i\quad(w\in\textstyle\bigoplus_i U_i).
\]
The $p_i$ span a totally singular subspace. For a vector with
$d_i$ coefficients $\lambda_i$ the change
$B(w,\sum_i\lambda_i p_i)$ on the four copies of $U$ cancels the
change on the hyperbolic planes. Thus $T$ is an isometry, and
$Tx=xT$. Set $y=TS$, so $yxy^{-1}=x^{-1}$.

Write $b=b_0$, $c=v_{0,0}$ and $d=d_0$. Then $yb=b$,
$yd=d+(1+x)c$ and, for $0\le j\le n$,
\begin{equation}\label{eq:metashift}
 y^jc=v_{0,j}+
       \mathbf1_{j=h-1}(1+x^{-1})b+\mathbf1_{j=h}(1+x)b .
\end{equation}
Indeed the shift followed by $T$ adds $b_0+b_{-1}$ precisely
on reaching $h-1$ and $h+1$. In between, $y$ interchanges $b_1$
and $b_{-1}$, so the second addition cancels the first.
Thus $y^nc=c$. Summing over $0\le j<n$ gives
\[
 \sum_{j\ {\rm even}}y^jc=(1+x)b,\qquad
 \sum_{j\ {\rm odd}}y^jc=(1+x^{-1})b .
\]
It follows that
\[
 (y^n-1)d
   =\sum_{j=0}^{n-1}(1+x^{(-1)^j})y^jc
   =\big((1+x)^2+(1+x^{-1})^2\big)b=0.
\]
The translates of $b,c,d$ span $A$ by \eqref{eq:metashift}.
Since $y^n$ commutes with $x,y$, it is the identity. If $x^iy^j$
acts trivially, fixing $b$ gives $i=0$ modulo four. For $0<j<n$
the projection of $(y^j-1)d$ to $U_0$ is the sum of its first
$j$ basis images, a nonzero vector because a nonempty proper
initial segment is not constant on both parity classes. Thus the
action is faithful.

Now $u^j=x^{-(j\bmod2)}y^j$, so on these binary labels
\[
       N_{-u}c=(1+x)b+x^{-1}(1+x^{-1})b=N_x b .
\]
Hence $(0,b,c,d)$ satisfies \eqref{eq:metacycle}, and
Lemma~\ref{lem:inversecycle} gives pairing $B_A(d,N_x b)=1/2$.

\begin{proof}[Proof of Theorem~\ref{thm:invertfamily}]
If $\dim_F K[2]\ge2$, take two independent involutions of $K$
and $y^{n/2}$ to obtain $C_2^3$. If $4$ divides both $\exp K$
and $n$, take an element of order four in $K$ and use the
construction above. Existence passes to the whole group by
Section~\ref{sec:groups}. Suppose neither condition holds. The Sylow $2$-subgroup of
$K$ is then cyclic. If it has order at most two, the Sylow
$2$-subgroups of the semidirect product are abelian on at most
two generators. In the remaining case $n/2$ is odd and they are
dihedral. Theorem~\ref{thm:families} gives vanishing in both cases.

Finally, let $K=C_4$ and $n$ be a power of two at least four.
A proper subgroup whose image in $C_n$ is proper lies in the
abelian group $\langle x,y^2\rangle$. A proper subgroup projecting
onto $C_n$ intersects $\langle x\rangle$ in a subgroup of the
central $\langle x^2\rangle$ and is generated by that intersection
and one lift of a generator. Both kinds are abelian on at most
two generators. Theorem~\ref{thm:families} applies once more.
\end{proof}

In particular no finite list of groups can detect existence of
an obstruction by subgroup containment. Each group on such a list
would itself admit an obstruction, so the list would have to
contain every one of the minimal groups just constructed.

% transfers.tex
\appendix
\section{Two families with a cyclic subgroup of index two}\label{sec:appendix}

We prove equality of the two invariant dimensions in
\eqref{eq:dimtest} for
$G=K\rtimes\langle s\rangle$, where $K=\langle r\rangle$ has
order $m=2^a\ge2$ and $s$ has order two. Case $\mathrm C$ means
$srs=r$. Case $\mathrm D$ means $srs=r^{-1}$ and $m\ge4$.

\subsection{An integral resolution}
Put $N=\sum_{j=0}^{m-1}r^j$. In the periodic resolution of $\Z$
over $\Z[K]$, write $u_j$ for the generator in degree $j$ and
$d u_j=f_j u_{j-1}$ for $j>0$, with $f_j=r-1$ for odd $j$ and
$f_j=N$ for even $j$. Extend the action by
$s(\alpha u_j)=(s\alpha s)\epsilon_j u_j$. Take $\epsilon_j=1$
in case $\mathrm C$. In case $\mathrm D$ use
\[
    \epsilon_{2k}=(-1)^k,\qquad
    \epsilon_{2k+1}=(-1)^{k+1}r^{-1}.
\]
This gives $s^2=1$ and commutes with the differentials by
$r^{-1}-1=-r^{-1}(r-1)$ and $rN=N$.

Tensor over $\Z$ with the periodic resolution for $G/K$ on
generators $v_i$. The total complex with diagonal action resolves
$\Z$ by K\"unneth. Each bidegree is free over $\Z[G]$ on
$u_j\otimes v_i$, since its $2m$ translates form a basis up to signs.
Thus the free ranks in degrees zero to three are $1,2,3,4$.
By exactness and semisimplicity over $\Q$,
\[
           L\otimes\Q\simeq\Q\oplus\Q[G]\oplus\Q[G].
\]
For $n=|G|$ and $t$ the number of nonidentity involutions, the
symmetric square of a regular summand has $(n+1+t)/2$ orbits of
basis monomials, indexed by $g$ up to inversion. The two regular
summands give another $n$ orbits between them. The terms involving
the trivial summand give three orbits. Hence the right side of
\eqref{eq:dimtest} is
\begin{equation}\label{eq:targetdim}
             2n+4+t=
 \begin{cases}
 4m+7&\text{in case }\mathrm C,\\
 5m+5&\text{in case }\mathrm D .
 \end{cases}
\end{equation}

\subsection{The kernel in characteristic two}
Reduce the resolution modulo two. Exactness is preserved because
the images of the integral differentials are free abelian. We
write $\bar L=L/2L=\im d_4$ in the reduced complex. Put
\[
 R=F[K],\qquad X=1+r,\qquad P=1+r^2+\cdots+r^{m-2},
 \qquad l_j=d_4(u_j\otimes v_{4-j})\quad(0\le j\le4).
\]
The horizontal and vertical coefficients in positive respective
degrees are $f_j$ and $1+\epsilon_j^{-1}s$. The first four $l_j$
are independent over $R$ by their distinct components involving
$s$ in the vertical boundary. The element $l_4=N(u_3\otimes v_0)$
contributes one further $F$-line. The relation $d_4d_5=0$ gives
$s l_j=\epsilon_j(l_j+f_j l_{j-1})$, omitting the second term
for $j=0$. Thus their $R$-span is all of $\bar L$.

In case $\mathrm C$ name $l_0,l_1,l_2,l_3,l_4$ in order $a,b,c,d,e$.
In case $\mathrm D$ use
\[
 a=l_0,\quad b=r^{-1}l_1+a,\quad c=l_2+P b,\quad
 d=r^{-1}l_3+l_2+Pa,\quad e=l_4 .
\]
In both cases $\bar L=Ra\oplus Rb\oplus Rc\oplus Rd\oplus Fe$
with $re=e$. In case $\mathrm D$ use $XP=N$, $NP=0$ and
$sPs=P$ for the change of basis. The action extends semilinearly
over $R$ by conjugation and is given by
\begin{equation}\label{eq:stable}
\begin{array}{c|ccccc}
 &sa&sb&sc&sd&se\\ \hline
 \mathrm C&a&b+Xa&c+Nb&d+Xc&e+Nd\\
 \mathrm D&a&rb&c+Na&rd+Nb&e+Nc+Nd .
\end{array}
\end{equation}

\subsection{Orbit sums}
Write $h=m/2$, $V=(\Sym^2\bar L)^K$ and $\delta=1+s$ on $V$.
Products are in the symmetric algebra and $N$ acts diagonally
on them. For distinct letters $u,v$ from $a,b,c,d$ write
\[
\begin{gathered}
 [uv]_j=N(u\cdot r^jv),\qquad B_{u,j}=N(u\cdot r^ju),\qquad
 C_u=\sum_{k=0}^{h-1}r^k(u\cdot r^hu),\\
 A_u=B_{u,0}=(Nu)^2,\qquad U_u=e(Nu).
\end{gathered}
\]
Indices are read modulo $m$. In particular $B_{u,h}=0$ because
the orbit has size $h$. A basis of $V$ consists of the orbit sums
\begin{itemize}[leftmargin=2em]
\item $[uv]_j$ for $u<v$ in alphabetical order and $0\le j<m$,
\item $B_{u,j}$ for $0\le j<h$, together with $C_u$, for each $u$,
\item the four $U_u$ and $e^2$.
\end{itemize}
Thus $\dim V=6m+4(h+1)+5=8m+9$. The binary invariant
dimension is $\dim V-\rank\delta$. By \eqref{eq:targetdim} and
\eqref{eq:dimtest} it suffices to prove
\[
        \rank\delta\ge4m+2\quad(\mathrm C),\qquad
        \rank\delta\ge3m+4\quad(\mathrm D).
\]
We call the span of the $[uv]_j$ the $uv$ block. In computations
one may shift both arguments of $N(u\cdot v)$ by the same power
of $r$. Also $\sum_j[uv]_j=(Nu)(Nv)$.

\subsection{The direct product}
First $\delta U_a,\delta U_b,\delta U_d$ give $(Na)(Nd)$,
$(Nb)(Nd)$ and $A_d$. For each pair $(u,v)=(a,b),(c,d)$,
modulo these three vectors we have
\[
            \delta[uv]_j=B_{u,j}+B_{u,j+1}\qquad(0\le j<h).
\]
In the second pair the extra term is $(Nb)(Nd)$.
Since $B_{u,h}=0$ these give $h$ independent vectors per pair.

Put $\eta_j=[uv]_j+[uv]_{j-1}$. Projection to the $uv$ block gives
\[
 \delta B_{v,j}\longmapsto\eta_j+\eta_{-j}\quad(1\le j<h),
 \qquad \delta C_v\longmapsto\eta_h .
\]
Indeed one replaces $v$ by $v+Xu$ in the orbit sums. For $C_v$
the two mixed terms on the half orbit combine to give a full norm.
The only relation among the $\eta_j$ is their total sum. The
displayed $h$ vectors have disjoint supports in the $\eta_j$
before imposing this relation and none uses $\eta_0$.
They are independent. The two pairs have now added $2m$ images.

Finally $\delta[ad]_j=[ac]_j+[ac]_{j+1}$ for $0\le j<m-1$,
and $\delta[bc]_0$ has a new $A_b$ coordinate. The images
$\delta[bd]_j$ for $0\le j<m-1$ project to
$[bc]_j+[bc]_{j+1}$ in the previously unused $bc$ block.
This gives $3+2m+(m-1)+1+(m-1)=4m+2$ independent images.

\subsection{The dihedral group}
Set $(a_0,c_0)=(a,c)$ and $(a_1,c_1)=(b,d)$. The four blocks
between these two pairs form a stable subspace. Filter it by
the number of letters of the form $c_i$ in a block. For $u$ from
pair zero and $v$ from pair one, the action of $s$ on
$[uv]_j$ replaces $j$ by $1-j$ modulo earlier blocks. This gives
$h$ transpositions per block. Lifting independent images from
the successive quotients gives at least $2m$ images.

Modulo those four blocks we have, for $(u,v)=(a_i,c_i)$,
\[
 \delta[uv]_j=[uv]_j+[uv]_{-j}+A_u,\qquad
 \delta U_u=\sum_{j=0}^{m-1}[uv]_j,\qquad
 \delta U_v=A_v .
\]
The first formula gives $h$ independent vectors for $0\le j<h$,
starting with $A_u$. The second adds one because its coordinates
at $0,h$ are both one. The third adds a further one. The two
pairs together give $2m+2(h+2)=3m+4$ images including the earlier
blocks. This proves that \eqref{eq:dimtest} gives zero in both cases.

% abelian.tex
\section{Abelian groups on two generators}\label{sec:abapp}

Let $G=C_m\times C_l=\langle r\rangle\times\langle s\rangle$,
with $m\ge l\ge4$ powers of two, and put $n=ml$. We prove
\begin{equation}\label{eq:rank2}
 H^1(G,L\otimes L)\twoheadrightarrow H^1(G,\Sym^2 L)
                   \simeq(\Z/(l/2))^3 .
\end{equation}
Use the tensor product of the integral periodic resolutions, with
free ranks $1,2,3,4$ in degrees zero through three. As before
write $S=\Sym^2 L$ and put $T=L\otimes L$.

\subsection{A lower bound from the tensor square}
Take the complex $C$ with $L$ in degree four, followed by
$P_3,\ldots,P_0$ in descending degrees. Its only homology is $\Z$
in degree zero. The complex $C\otimes C$ has the same homology
by K\"unneth and has $T$ in degree eight. Every lower term is
free over $\Z[G]$, since each summand has a free tensor factor.
Dimension shifting in Tate cohomology gives
\[
      H^1(G,T)\simeq\widehat H^{-7}(G,\Z)
                 =H_6(G,\Z)\simeq(\Z/l)^3 .
\]
The last equality follows by K\"unneth from the bidegrees
$(1,5),(3,3),(5,1)$, since positive even homology of either
cyclic factor is zero. The interchange of complexes with Koszul
signs induces the identity on the resolved copy of $\Z$. On the
top term it is the ordinary flip $\tau$, since $4\cdot4$ is even.
Naturality of dimension shifting therefore makes $\tau$ act as
the identity on $H^1(G,T)$.

The integral symmetrization $j:S\to T$, $uv\mapsto
u\otimes v+v\otimes u$, satisfies $j\pi=1+\tau$.
Thus $j_*\pi_*$ is multiplication by two and
$|\im\pi_*|\ge(l/2)^3$. On restriction to
$J=\langle r,s^{l/2}\rangle$ the resolution stays free.
Appendix~\ref{sec:appendix} and the independence of resolution
after \eqref{eq:dimtest} give $H^1(J,S)=0$. Hence
$[G:J]=l/2$ kills $H^1(G,S)$ by transfer.
It now suffices to prove that $\dim_F H^1(G,S)[2]\le3$.
Indeed a group with this rank and exponent bound has at most
$(l/2)^3$ elements, with equality only for the group in
\eqref{eq:rank2}.

\subsection{A hyperplane in two copies of the second kernel}
As in \eqref{eq:targetdim}, the rational invariant dimension is
$2n+7$, since there are three nonidentity involutions. By
\eqref{eq:dimtest} the desired bound becomes
\begin{equation}\label{eq:rank2upper}
               \dim_F\big(\Sym^2\bar L\big)^G\le2n+10,
                      \qquad \bar L=L/2L .
\end{equation}
Work over $F$ and put
\[
 R=F[G],\quad X=1+r,\quad Y=1+s,\quad
 N_r=\sum_{i=0}^{m-1}r^i,\quad N_s=\sum_{i=0}^{l-1}s^i,\quad N=N_rN_s.
\]
Order the two basis elements so that $d_1=(Y,X)$. In $R^2$ set
\[
 a=(N_s,0),\quad u=(X,Y),\quad b=(0,N_r),\qquad
 D=Ru,\qquad U=Ra+Ru+Rb .
\]
These are the columns of the second differential, so
$U=\ker(d_1:R^2\to R)$ has dimension $n+1$.
Moreover $D\simeq R/FN$ since the simultaneous kernel of $X,Y$
in $R$ is $FN$. As $Xa=N_su$, $Yb=N_ru$, $Ya=Xb=0$,
we have $U=Fa\oplus D\oplus Fb$ as vector spaces, with trivial
action on $U/D$.

In consecutive pairs of coordinates in $R^4$ the fourth
differential has columns
\[
            (a,0),\quad(u,0),\quad(b,a),\quad(0,u),\quad(0,b).
\]
Thus $\bar L$ is the hyperplane in $U\oplus U$ equating the
$b$ coordinate of the first copy with the $a$ coordinate of
the second. The columns satisfy the equation, which is invariant,
and $\dim\bar L=2n+1$.

Project $(\Sym^2\bar L)^G$ to the mixed summand $(U\otimes U)^G$.
The target has dimension $n+4$. Indeed tensoring the truncated
resolution $U\to R^2\to R$ with itself realizes $U\otimes U$ as
another fourth kernel, differing from $\bar L$ by free summands
up to stable isomorphism. The difference in dimensions is
$(n+1)^2-(2n+1)=n^2$, so the difference in invariant dimensions
is $n$. Also $\dim\bar L^G=4$, since the third differential kills
the four orbit sums in $R^4$, all its entries belonging to the
augmentation ideal.

\subsection{The two pure summands}
An element of the kernel of this projection consists of two
invariant terms in $\Sym^2 U$. Write $\mu$ for the functional
defining the hyperplane above. The contraction
$xy\mapsto\mu(x)y+\mu(y)x$ vanishes on $\Sym^2\bar L$.
It follows that the first term has zero contraction with the
$b$ coordinate, and the second with the $a$ coordinate.
For the first term this gives
\[
    w=Aa^2+Bb^2+af+\eta,\qquad
    A,B\in F,\quad f\in D,\quad \eta\in\Sym^2D .
\]
Comparing the $aD$ component under the action gives $f\in D^G$.
The exact sequence $0\to FN\to R\to D\to0$ identifies
$D^G$ with $H^1(G,F)$, of dimension two.

Both $A$ and $B$ vanish. To see this, take $t=r^{m/2}$, so
$tb=b$ and
\[
       ta=a+\gamma u,\qquad
       \gamma=(1+r+\cdots+r^{m/2-1})N_s .
\]
For $z\in R$ write $[v]z$ for its coefficient at $v\in G$. The
functional $\lambda(zu)=[1]z+[t]z$ on $D$ is well defined and
$t$-invariant. It takes value one on $\gamma u$ and kills $f$.
Indeed if $f=zu$, then $Xz\in FN$, so $X^2z=0$ and $tz=z$
because $m/2$ is even. Apply $\Sym^2\lambda$ to
\[
                  (1+t)\eta=A(\gamma u)^2+(\gamma u)f
\]
to get $A=0$. Using $s^{l/2}$ and interchanging the factors gives
$B=0$, with no mixed term since $a$ and $f$ are fixed by $s$.

Finally $\dim(\Sym^2D)^G=n/2+1$. Indeed we have an exact sequence
\[
 0\longrightarrow R\xrightarrow{\ z\mapsto N\cdot z\ }
        \Sym^2R\longrightarrow\Sym^2D\longrightarrow0 ,
\]
where the dot is the product in the symmetric algebra. The first
map is injective as multiplication by a nonzero linear form.
Taking invariants remains exact since $H^1(G,R)=0$. The first
two invariant dimensions are $1$ and $n/2+2$, the latter by the
orbit count for a regular summand in Appendix~\ref{sec:appendix}.
For fixed $f$ any two choices of $\eta$ differ by an invariant.
Hence the possible $w$ form a space of dimension at most
$2+(n/2+1)$. Interchanging the cyclic factors gives the same bound
for the second term. With the mixed summand the total is at most
\[
                      (n+4)+2(n/2+3)=2n+10 .
\]
This proves \eqref{eq:rank2upper} and hence \eqref{eq:rank2}.

% edges.tex
\section{A rank bound on two disjoint edges}\label{sec:edgeapp}

Let $V=P_1$ be the space of linear forms on $G=F^3$, and let
$h:P_7\to F$ be linear with $h(\Delta)=1$. Recall that $\Delta$
is the product of the seven nonzero elements of $V$. For $a\in V$
the space $K_a$ is spanned by products of three linear forms
whose sum is $a$. Write $r_{ab}$ for the rank of $h((a+b)fg)$
on $K_a\times K_b$.

\begin{lemma}\label{lem:twoedges}
There are two edges with no common endpoint and with both ranks
at least three.
\end{lemma}
\begin{proof}
For $v\in G\setminus\{0\}$ put
\[
 u_v=\prod_{\substack{x\ne0\\x(v)=0}}x,\qquad
 \Pi_v=\prod_{x(v)=1}x,\qquad p_{a,v}=\Pi_v/a\quad\text{if }a(v)=1.
\]
With $u_0=0$, the map $v\mapsto u_v$ identifies $G$ linearly
with $K_0$. Indeed, writing $d(a,b)=ab(a+b)$ for the product
of the three nonzero elements of a plane with basis $a,b$, we have
\[
       u_v=v_1 d(X_2,X_3)+v_2 d(X_3,X_1)+v_3 d(X_1,X_2).
\]
The formula
follows by expanding $d(a,b)$ for a basis of the kernel of
evaluation at $v$. The three complementary minors of the two
rows give $v$, and the displayed three cubics are independent.
Also $p_{a,v}\in K_a$ since the four linear forms nonzero at
$v$ sum to zero.

\smallskip
\noindent\emph{Edges through zero.}
For each $a\ne0$ with $r_{0a}<3$ choose a plane $P_a\subset V$
whose product $d_{P_a}$ is in the left kernel, so that
$h(a d_{P_a}K_a)=0$. Necessarily $a\in P_a$. Otherwise the three
factors left in $\Delta/(a d_{P_a})$ sum to $a$, a contradiction.

For two such points $a,b$ we have $b\in P_a$ or $a\in P_b$.
Otherwise the planes meet at a nonzero $c$ with $a,b,c$
independent, and
\[
 \Delta=a d(a,c)\,b(a+c)(b+c)+b d(b,c)\,a(a+c)(b+c).
\]
Both terms are killed by $h$. If three independent such points
existed, each of their planes could contain at most one of the
other two. Hence, in cyclic order, $P_a=\langle a,b\rangle$,
$P_b=\langle b,c\rangle$, $P_c=\langle c,a\rangle$.
This is impossible as well, since
\[
       \Delta=\sum_{\rm cyc}a d(a,b)\,bc(a+b+c),
       \qquad \sum_{\rm cyc} ab(a+b)=(a+b)(b+c)(c+a).
\]
Thus the points with $r_{0a}<3$ span a space of dimension at most
two. At least four edges through zero have rank three.

\smallskip
\noindent\emph{An edge away from zero.}
Fix $b$ with $r_{0b}=3$. The map $\pi:K_b\to V$ given by
$\pi(f)(w)=h(b u_w f)$ is onto. For distinct nonzero $a,b$ let
$v,w$ be the two points with $a(v)=b(v)=a(w)=b(w)=1$. We have
\begin{equation}\label{eq:fourpoint}
          p_{a,v}+p_{b,v}=u_w,\qquad (a+b)p_{a,v}=b u_w .
\end{equation}
In fact if $\Pi_v=abxy$ then $x+y=a+b$ and $x(w)=y(w)=0$.
This gives the first identity and multiplying it by $b$ gives
the second since $a p_{a,v}=b p_{b,v}$.

The row space of the pairing on $K_a\times K_b$ consequently
contains the functionals $f\mapsto\pi(f)(w)$ for all
$w\in\ker(a+b)$. The two points just used span this kernel,
and \eqref{eq:fourpoint} gives both rows. The subspace has dimension
two by surjectivity of $\pi$.

Suppose $r_{ab}\le2$ for every $a\notin\{0,b\}$. Choose a nonzero
$v\in\ker b$. For each $a$ with $a(v)=1$, equality of the two
row spaces gives a unique $w_a\in\ker(a+b)$ such that
\[
               h((a+b)p_{a,v}f)=\pi(f)(w_a)\qquad(f\in K_b).
\]
Fix such an $a$. For any nonzero $t\in V$ with $t(v)=0$, let
$z_t$ be the point other than $v$ at which $a$ and $a+t$ both
take value one. Add the rows for $a$ and $a+t$. The terms
in $\Pi_v$ cancel, leaving $b(p_{a,v}+p_{a+t,v})=b u_{z_t}$
inside the pairing by \eqref{eq:fourpoint}. Hence
$w_a+w_{a+t}=z_t$. Evaluating $a+b+t$ gives
\[
                         t(w_a)=1+b(z_t).
\]
For $t=b$ the right side is one. For the other two nonzero
$t$ vanishing at $v$ it is zero, since
$\ker t\cap\ker b=\langle v\rangle$ and $z_t\notin\{0,v\}$.
Those two $t$ sum to $b$, contradicting linearity.

Thus $r_{ab}\ge3$ for some $a\notin\{0,b\}$. At least two of the four
edges through zero already found avoid its endpoints.
\end{proof}

% verification.tex
\section*{Verification and use of AI}
Theorems~\ref{thm:toric}, \ref{thm:table}, \ref{thm:512}
and~\ref{thm:symmetry} have proofs independent of the supplementary
programs. Theorem~\ref{thm:minimum} and the first two columns of
Corollary~\ref{cor:orders} use the exhaustive calculation of
Section~\ref{sec:finite}. The other columns use only the examples
and the bounds in the text.

The supplementary
program \texttt{bar\_check.py} also computes the three cocycles on
normalized bar cochains and tests membership in the image of the
second differential. The ranks of the coefficient and augmented
matrices are $513,514$ for each example of
Proposition~\ref{prop:cube} and $2103,2104$ for
Proposition~\ref{prop:ten}. In each case the two ranks agree
on every maximal proper subgroup. The program
\texttt{verify\_pointed\_obstruction.py} checks the two ten dimensional
types using relations for a Sylow subgroup, and
\texttt{order\_eight.py} checks the invariant dimensions $23$ and $25$ in
Appendix~\ref{sec:appendix} at $m=4$ using another resolution.
For Lemma~\ref{lem:twoedges}, \texttt{edge\_ranks.py} checks all
$2^{14}$ restrictions of $h$ with $h(\Delta)=1$ to the span
of $\Delta$ and the entries of the $28$ polynomial matrices in
\eqref{eq:edges}, a space of dimension $15$.

As an independent check of the minimum for $M_1$,
\texttt{minimal\_order.py} works upwards from small subgroups
and includes an inconsistent subsystem of eight equations for the
action of order $32$. The separate file \texttt{check\_lattice.py}
in the \texttt{independent} directory verifies a second set of
witnesses for vanishing at order $256$. It uses $1309$ block
presentations, allowing odd lines and even planes at the same
scale, and checks $136868$ overlap equations after identifying
isometric presentations. Vanishing at order $256$ alone implies
vanishing at all smaller powers of two by adjoining orthogonal
lines of order two and applying Lemma~\ref{lem:sum}.

OpenAI Codex was used in the research and in the preparation of
this article, including the construction of examples, derivation
and checking of proofs, implementation of the computations and
writing of the text.

% references.tex

\end{document}